\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,mathrsfs,bm}
\usepackage[margin=1in]{geometry}
\usepackage{tikz,xurl}
\usepackage{microtype}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns,decorations.pathreplacing}
\definecolor{provedG}{HTML}{15803D}
\definecolor{provedGfill}{HTML}{86EFAC}
\definecolor{priorG}{HTML}{059669}
\definecolor{priorGfill}{HTML}{D1FAE5}
\definecolor{exclRfill}{HTML}{FCA5A5}
\definecolor{openGr}{HTML}{E2E8F0}
\definecolor{openGrE}{HTML}{64748B}
\definecolor{accB}{HTML}{1D4ED8}
\definecolor{accBfill}{HTML}{BFDBFE}
\definecolor{accA}{HTML}{D97706}
\definecolor{accAfill}{HTML}{FDE68A}
\definecolor{inkD}{HTML}{111827}
\definecolor{inkM}{HTML}{4B5563}

\hypersetup{
  pdftitle={Stable Particles and Scattering States Proven in the 3D Ising Scaling Limit},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\cH}{\mathcal H}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\spec}{spec}
\numberwithin{equation}{section}
\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt
\allowdisplaybreaks[2]

\title[Stable Particles in the 3D Ising Scaling Limit]{Stable Particles and Scattering States Proven in the 3D Ising Scaling Limit}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25438636}{December 20, 2026, 04:48 UTC}\footnotemark[1]\;\textperiodcentered\;\href{https://mathpreprints.org/RKYVV.BPDZD}{mathpreprints.org/RKYVV.BPDZD}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove that massive scaling limits of the three-dimensional Ising model
contain stable particles. We treat a magnet near its Curie point: just above
the critical temperature, with or without a weak magnetic field, or exactly
at it in a weak nonzero field. Each limit is a relativistic quantum field
theory in two space dimensions with a smallest positive mass. In two special
cases the limit was known to exist and to have such a mass, but it was open
whether an isolated particle or a continuum begins there.
We show that all masses
below twice the smallest positive mass are isolated, each with
finitely many kinds of particles. This holds in the whole Hilbert space, not
only for the states that the spin field creates. The spin field creates a
lightest particle, which gives the exact leading decay of the limiting spin
correlations. We also construct the incoming and outgoing scattering states
of all these particles. The proof counts states of low energy and needs no
small parameter.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC; \href{https://mathpreprints.org/RKYVV.BPDZD}{mathpreprints.org/RKYVV.BPDZD} and \href{https://github.com/david44hello/paper_3d-ising-stable-particles-scattering/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-20, 04:48 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25438636}{doi:10.5281/zenodo.25438636} (latest \href{https://doi.org/10.5281/zenodo.25438635}{25438635}) \textperiodcentered{} \href{https://github.com/david44hello/paper_3d-ising-stable-particles-scattering/tree/v1}{GitHub v1}
\item \textbf{2026-12-20, 12:07 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25448745}{doi:10.5281/zenodo.25448745} \textperiodcentered{} \href{https://github.com/david44hello/paper_3d-ising-stable-particles-scattering/tree/v2}{GitHub v2}
\item \textbf{2026-12-24, 05:30 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25586882}{doi:10.5281/zenodo.25586882} \textperiodcentered{} \href{https://github.com/david44hello/paper_3d-ising-stable-particles-scattering/tree/v3}{GitHub v3}
\end{itemize}}
{\renewcommand{\footnotesize}{\scriptsize}\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 Lean~4 source: \url{https://github.com/david44hello/paper_3d-ising-stable-particles-scattering/tree/main/lean}}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

Consider a three-dimensional Ising magnet close to its critical
temperature, perhaps in a weak magnetic field. Its spins are correlated
over a long but finite distance. We measure lengths in units of this
distance and let the magnet approach its critical point. The spins then
converge to a random field on $\R^3$. If we read one of the three
directions as imaginary time, this field describes a relativistic quantum
theory in two space dimensions. Its correlations decay exponentially, and
the rate of decay $m>0$ is the mass gap of the theory: apart from the
vacuum, there are no states of mass less than~$m$.

Does this theory have particles? The gap does not tell us. A particle is
an isolated value of the mass, and the masses above the gap could just as
well form a continuum that begins at $m$. The official description of the
Yang--Mills Millennium problem raises the same question. The problem asks for
a mass gap, and among its natural extensions Jaffe and Witten first
name ``the existence of an isolated one-particle state (an upper gap, in
addition to the mass gap)''~\cite[Sec.~5]{JW}. Here we prove an upper gap for a different theory, the scaling limit of the Ising model, which has no gauge symmetry and lives in one dimension fewer.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>={Stealth[length=2.4mm]}]
\newcommand{\planeframe}{%
  \draw[inkM] (-1.7,-1.5) rectangle (3.1,1.5);
  \draw[inkD] (0,-1.5) -- (0,-1.6) node[below,inner sep=2pt] {$\mathstrut T_c$};
  \node[below,inner sep=2pt] at (2.1,-1.6) {$\mathstrut$temperature};
  \node[rotate=90,inner sep=0pt] at (-2.3,0) {magnetic field};
  \draw[inkD] (-1.7,0) -- (-1.8,0) node[left,inner sep=1.5pt] {$0$};
  \filldraw[fill=white,draw=inkD,line width=0.9pt] (0,0) circle (0.11);}
\newcommand{\massaxisB}{%
  \draw[inkM] (0,0) rectangle (8.3,1.0);
  \draw[inkD,->] (0,-0.32) -- (8.7,-0.32) node[right,inner sep=2pt] {mass};
  \foreach \xx/\lab in {0/{$0$},2.95/{$m$ (gap)},5.9/{$2m$}}{\draw[inkD] (\xx,-0.24) -- (\xx,-0.40) node[below,inner sep=2pt] {\strut\lab};}
  \fill[inkD] (0,0.5) circle (0.11);
  \node[inkD,above right,inner sep=1.5pt] at (-0.16,1.0) {\strut vacuum};}
\begin{scope}[shift={(0,4.55)}]
  \node[right,font=\small\bfseries,inner sep=0pt] at (-2.45,1.9) {Previously known: \textcolor{priorG}{\normalfont\small limit and gap}};
  \fill[openGr] (-1.7,-1.5) rectangle (3.1,1.5);
  \node[openGrE,font=\large\bfseries] at (-0.85,0.75) {?};
  \node[openGrE,font=\large\bfseries] at (1.6,0.75) {?};
  \node[openGrE,font=\large\bfseries] at (1.6,-0.75) {?};
  \draw[priorG,line width=2pt] (0,0) -- (3.1,0) (0,-1.5) -- (0,1.5);
  \planeframe
  \begin{scope}[shift={(4.4,-0.5)}]
    \fill[exclRfill!45] (0,0) rectangle (2.95,1.0);
    \fill[openGr] (2.95,0) rectangle (8.3,1.0);
    \node at (1.5,0.5) {none};
    \node[inkM] at (5.63,0.5) {isolated masses or a continuum?};
    \draw[inkM] (2.95,0) -- (2.95,1.0);
    \node[inkD,right,inner sep=0pt] at (0,2.4) {masses for the two green lines};
    \massaxisB
  \end{scope}
\end{scope}
\begin{scope}
  \node[right,font=\small\bfseries,inner sep=0pt] at (-2.45,1.9) {This paper: \textcolor{provedG}{\normalfont\small limit, gap and particles}};
  \fill[openGr] (-1.7,-1.5) rectangle (0,1.5);
  \fill[provedGfill] (0,-1.5) rectangle (3.1,1.5);
  \node[openGrE,font=\large\bfseries] at (-0.85,0.75) {?};
  \begin{scope}
    \clip (0,-1.5) rectangle (3.1,1.5);
    \foreach \uu in {0.13,0.38,1.1,4.5}{
      \draw[provedG,line width=0.7pt] plot[domain=0:3.1,samples=60] (\x,{\uu*pow(\x,1.56)});
      \draw[provedG,line width=0.7pt] plot[domain=0:3.1,samples=60] (\x,{-\uu*pow(\x,1.56)});}
  \end{scope}
  \draw[provedG,line width=2pt] (0,0) -- (3.1,0) (0,-1.5) -- (0,1.5);
  \planeframe
  \begin{scope}[shift={(4.4,-0.5)}]
    \fill[exclRfill!45] (0,0) rectangle (2.95,1.0);
    \fill[provedGfill!50] (2.95,0) rectangle (5.9,1.0);
    \fill[provedGfill] (5.9,0) rectangle (8.3,1.0);
    \fill[pattern=north east lines,pattern color=provedG] (5.9,0) rectangle (8.3,1.0);
    \node at (1.5,0.5) {none};
    \foreach \xx in {5.48,5.65,5.76,5.83}{\draw[provedG,line width=0.8pt,dashed] (\xx,0) -- (\xx,1.0);}
    \node[font=\small\bfseries,inner sep=0pt] at (4.23,0.5) {isolated only};
    \node[fill=provedGfill,inner sep=2.5pt] at (7.1,0.5) {particle pairs};
    \node[inkD,right,inner sep=0pt] at (0,2.4) {masses for every green curve};
    \massaxisB
    \draw[provedG,line width=3.2pt] (2.95,0) -- (2.95,1.0);
    \node[provedG,font=\small\bfseries,above,inner sep=1.5pt] at (2.95,1.0) {\strut lightest particle};
    \node[provedG,above,inner sep=1.5pt] at (5.75,1.0) {\strut possibly more};
  \end{scope}
\end{scope}
\end{tikzpicture}
\caption{Left: the plane of temperature and field near the critical point (circle). Each green curve into the critical point
has its own limiting quantum theory. The limit and its mass gap were known from our earlier papers for the two green
lines of the upper panel, at zero field above $T_c$~\cite{Hot} and at $T_c$ with a field~\cite{Mag}. Right: the masses of the limiting theory.
We prove that all masses below $2m$ are isolated (Theorem~\ref{thm:main}).
The solid line is the lightest particle, which the spin field creates. The dashed lines stand for further particles.
We do not know whether there are any, and they could accumulate only at $2m$. From $2m$ on, pairs of particles fill the whole half-line, and
other states may exist there as well.}
\label{fig:result}
\end{figure}

In fact we control all masses below $2m$, the smallest mass of a pair of
particles (Figure~\ref{fig:result}). From $m$ up to $2m$ there are only isolated masses, and
each of them belongs to finitely many kinds of particles. This holds in the
whole Hilbert space, including states that the spin field alone does not create. The spin field does create a lightest particle, and this particle
determines how the spin correlations decay at large distances. Finally, we
construct the states of several particles that move freely in the distant
past or in the distant future.

\subsection*{The scaling limits}
We use the infinite-volume nearest-neighbor Ising law on $\Z^3$, with
weights
\[
 \exp\bigg(\beta\sum_{\langle i,j\rangle}\sigma_i\sigma_j+
                     h\sum_i\sigma_i\bigg),\qquad \sigma_i\in\{-1,1\},
\]
where each unoriented bond occurs once. Let $\beta_c$ denote the critical
coupling. The first coordinate is Euclidean time, and $|x|$ is the
Euclidean length. We consider the random tempered distribution
\[
 X_R(f)=S^{-1}\sum_i f(i/R)\sigma_i,\qquad h=u/S,
\]
so $R$ lattice steps make up one unit of length, and the fixed number $u$
measures the strength of the magnetic field. The scale $R$ is an integer
tending to infinity. We choose $S$ so that the sum of the spins in a cube of
side $R$ has fluctuations of order $S$. There are two regimes.
\begin{enumerate}
\item In the \emph{thermal regime} the magnet approaches its critical
temperature from above. Here $\beta\uparrow\beta_c$ from below and
$u\in\R$, and with $G_\beta(i)=\E_{\beta,0}[\sigma_0\sigma_i]$ we take
\[
 \chi=\sum_i G_\beta(i),\qquad
 \xi^2=\frac{\sum_i |i|^2G_\beta(i)}{6\chi},\qquad
 R=\lfloor\xi+1/2\rfloor,\qquad S=(R^3\chi)^{1/2}.
\]
\item On the \emph{magnetic axis} the temperature is critical and the
field is not zero. Here $\beta=\beta_c$, $u\ne0$ and
$S=s_R$, where
$s_r^2=\sum_{i,j}e^{-(|i|^2+|j|^2)/r^2}G_{\beta_c}(i-j)$. So $s_r$ is the
typical size of the sum of the critical spins in a block of side $r$.
\end{enumerate}
In the plane of temperature and field, every $u$ in the thermal regime gives
a curve $h=u/S$ into the critical point, with its own limit (the curves in
Figure~\ref{fig:result}). On the magnetic axis all $u$ of the same sign lie on the same line, and their limits differ only in the units of length and field. Two cases
were known. For $u=0$ in the thermal regime, the limit and its gap come
from~\cite{Hot}, and on the magnetic axis from~\cite{Mag}. Both rest on
Huang's construction of the critical limit~\cite{Huang}. In
Section~\ref{sec:bulk} we add the field in the thermal regime.

\subsection*{The theorem}
The Hilbert space of the quantum theory carries an energy operator $H$ and
a momentum operator $P$. A particle of mass $\lambda$ with momentum $p$
has energy $\sqrt{\lambda^2+|p|^2}$, so the energy spectrum is always
continuous, simply because particles can move. The right question is
whether the \emph{invariant mass} $(H^2-|P|^2)^{1/2}$ has isolated values.
The states with one such value $\lambda$ form a \emph{mass shell}, and the
multiplicity of the shell is the number of independent states at
fixed momentum.

\begin{theorem}\label{thm:main}
In each of the two regimes above, the limiting field has the following
properties.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item It reconstructs a non-Gaussian local scalar Wightman
theory with unique vacuum and positive finite gap $m$.
\item Away from the vacuum, every compact invariant mass interval in
$[m,2m)$ contains only finitely many masses, each isolated and of finite
multiplicity.
\item The connected spin covariance in Euclidean space
satisfies for some $Z,\epsilon>0$
\[
 C_X(z)=\frac{Z}{4\pi|z|}e^{-m|z|}
       +O\!\left(\frac{e^{-(m+\epsilon)|z|}}{|z|}\right)
              \qquad (|z|\longrightarrow\infty).
\]
\item There are incoming and outgoing Poincar\'e-intertwining isometries
from the symmetric Fock space of all the shells in $[m,2m)$
into the physical Hilbert space.
\item The two-particle continuum has invariant mass support $[2m,\infty)$.
\end{enumerate}
\end{theorem}

In part (c), $C_X(z)$ is the covariance of the field at two points with
difference $z$. The formula says that at large distances the spins are
correlated as if they exchanged one particle of mass $m$. The number $Z$ measures how strongly
the spin field creates this particle from the vacuum. In part (d), the symmetric Fock
space consists of the states of any number of bosons that do
not interact, with masses in $[m,2m)$. The two isometries send such a state
to the state of the Ising theory that looks like it in the distant past, or
in the distant future. The Poincar\'e group means its connected component.
Part (e) speaks of the states of two particles of mass $m$. Their masses fill
the half-line from $2m$ on, where other states may exist as well.

There may be infinitely many masses below $2m$, but only finitely many
below any $b<2m$. The theorem does not say how many kinds of particles
there are, whether there is a second mass below $2m$, or whether the
lightest particle has multiplicity one. It also does not say that the scattering states
span the whole Hilbert space (asymptotic completeness). Whether the
particles really influence each other is the subject of~\cite{Scatter}. There we
prove that at zero field the two isometries in part~(d) are different.

\subsection*{What was known}
Isolated particles are well understood when a small parameter is
available. Glimm, Jaffe and Spencer~\cite{GJS} proved that weakly coupled
$P(\varphi)_2$ theories have an isolated particle of smallest mass, and
Spencer and Zirilli~\cite{SZ} showed, for even interactions and again at
weak coupling, that the mass spectrum below $2m$ is discrete and of finite multiplicity. In three
space-time dimensions, the dimension of this paper, the weakly coupled
$\varphi^4$ theory has a mass gap~\cite{FO} and an isolated one-particle
state~\cite{Burnap}. The Ising limit has no coupling constant that can be taken small.

Glimm and Jaffe~\cite{GJ} found particles without such a parameter. They
showed that the two-point functions of $\varphi^4$ theories in the
single-phase region and of nearest-neighbor Ising models have a
one-particle pole for almost every value of the mass. Their result leaves an
exceptional set of masses, and it concerns the states that the spin
creates.

On the lattice, at a fixed temperature above the critical one, Campanino,
Ioffe and Velenik~\cite{CIV} proved the sharp decay of the spin
correlations in every dimension, and Ott~\cite{Ott} did so at a fixed
nonzero field. Bricmont and Fr\"ohlich~\cite{BF} treat high temperatures, as well as low temperatures in dimension at least three, where Schor~\cite{Schor} earlier studied the particle structure. These estimates
are not uniform as the critical point is approached, so they do not tell us
what happens in the scaling limit. In the plane, D'Alimonte and
Manolescu~\cite{DM} proved decay estimates for the random-cluster model that hold uniformly all the way to the critical point, up to constant factors.

Much more is expected for the planar Ising model at its critical temperature in
a magnetic field. Zamolodchikov~\cite{Zam} predicted eight particles there, with
masses related to the Lie algebra $E_8$, three of them below $2m$. For the
scaling limit constructed in \cite{CGN}, Jiang and
Klausen~\cite{JK} proved that the masses created by the spin field are isolated below $2m$. They used a method that was developed for the planar $O(3)$
model in~\cite{Othree}: they counted the states on a spatial circle. We count
states as well, but in three dimensions there are two spatial periods, and
we also want to reach the states that the spin field does not see.

This paper answers part of~\cite[Question 9.1]{Mag}, where we asked for a
stable particle, that is, an isolated and simple eigenvalue at $m$. We prove
that $m$ is an isolated eigenvalue of the mass operator, and we leave open
whether it is simple. It also answers part of~\cite[Question 9.2]{Mag}, on
the disordered side. We do not treat the ordered phase. For the
critical exponents on that side see~\cite{Ordered,Widom}.

\subsection*{How the proof works}
The idea is to count states (Figure~\ref{fig:counting}). We put the theory on a spatial torus of side $w$,
where the energy has discrete values. For every $y<2m$ we show that at most
$C_yw^2$ states have energy at most $y$, if $w$ is a large power of two and
the lattice is fine enough (Theorem~\ref{thm:count}). So the
number of low-energy states grows at most like the area.

Now suppose that some interval $[m,b]$ with $b<2m$ contained infinitely many
masses, or a mass of infinite multiplicity. Then for every $n$ there
would be $n$ independent states at each momentum. We give each of them the
same wave packet, with momenta spread evenly over a small square $[-a,a]^2$. If we
translate such a packet by the points of the lattice $(\pi/a)\Z^2$, we get
orthogonal states. A region of side $w/4$ in the torus contains about $(aw/4\pi)^2$
of these points. By comparing traces, we show that at least a fixed fraction
of the translated packets gives independent states of low energy on the torus. If
$N(y)$ is the number of states with energy at most $y$, then for some $c>0$
and every large power of two $w$
\[
 c\,n\left(\frac{aw}{4\pi}\right)^2\le N(y)\le C_yw^2 .
\]
Neither $c$ nor $C_y$ depends on $n$, so this is impossible for large $n$. The
argument works for every kind of state, whether or not the spin field
creates it.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>={Stealth[length=2.4mm]}]
\begin{scope}
  \foreach \kk in {3,2,1}{
    \begin{scope}[shift={(0.34*\kk-0.34,0.34*\kk-0.34)}]
      \filldraw[fill=accBfill,draw=accB,line width=0.8pt] (-1.3,-1.3) rectangle (1.3,1.3);
    \end{scope}}
  \draw[inkD,->] (-1.9,0) -- (2.75,0) node[right,inner sep=2pt] {$p_1$};
  \draw[inkD,->] (0,-1.9) -- (0,2.55) node[above,inner sep=2pt] {$p_2$};
  \draw[inkD] (-1.3,0.08) -- (-1.3,-0.08) (1.3,0.08) -- (1.3,-0.08);
  \node[below,inner sep=3pt] at (-1.0,0) {$-a$};
  \node[below,inner sep=3pt] at (1.1,0) {$a$};
  \draw[inkM,<->] (1.52,-1.38) -- (2.2,-0.70) node[midway,below right,inner sep=1pt] {$n$ states};
  \node[align=center] at (0.35,-2.75) {$n$ independent states of low mass,\\spread evenly over a square of momenta};
\end{scope}
\draw[inkM,line width=1.2pt,->] (3.95,0.3) -- (5.55,0.3) node[midway,above,inner sep=4pt] {translate};
\begin{scope}[shift={(8.75,0.3)}]
  \fill[accBfill!35] (-2.2,-2.2) rectangle (2.2,2.2);
  \draw[inkD,line width=0.8pt] (-2.2,-2.2) rectangle (2.2,2.2);
  \foreach \yy in {-2.2,2.2}{\draw[inkD,line width=0.8pt,->] (-0.2,\yy) -- (0.22,\yy);}
  \foreach \xx in {-2.2,2.2}{\draw[inkD,line width=0.8pt,->>] (\xx,-0.2) -- (\xx,0.32);}
  \draw[accB,thin] (-0.55,-0.55) rectangle (0.55,0.55);
  \foreach \ii in {-2,-1,0,1,2}{\foreach \jj in {-2,-1,0,1,2}{\fill[accB] (0.22*\ii,0.22*\jj) circle (0.055);}}
  \draw[inkM,<->] (-2.2,-2.5) -- (2.2,-2.5) node[midway,below,inner sep=3pt] {$w$};
  \draw[inkM,<->] (-0.55,0.75) -- (0.55,0.75) node[midway,above,inner sep=2pt] {$w/4$};
  \node[right,align=left] at (2.55,0.55) {spacing $\pi/a$:\\all copies are\\orthogonal};
  \draw[inkM,thin] (2.55,0.55) -- (0.62,0.2);
\end{scope}
\end{tikzpicture}
\caption{Too many states on a torus of side $w$. Left: the same packet of momenta for $n$ independent states. Right: the points by which we translate
the packets. If $n$ is large, this gives more states of low energy than the torus has room for (Theorem~\ref{thm:count}, for large $w$).}
\label{fig:counting}
\end{figure}

\emph{Why the count grows like the area.} The partition function of a box
does not know which of its three directions we call time. If we read time
along a long side, then only the vacuum survives. We use this to show that
a torus with sides $2w$ has almost the same partition function as four
independent tori with sides $w$, even for quite short times. If the four
tori together have energy at most $y<2m$, then at most one of them is
excited, because each excitation costs almost $m$ or more. So the number of
low-energy states grows by a factor of at most about four when we double $w$,
and this is the growth of the area. In the plane there is one spatial period to double. Here
we double two of them, one after the other, and so we need estimates that
also hold for long and thin tori.

\emph{Why we need the exact rate.} The last step breaks down if an
excitation on the torus could cost less than almost $m$. We therefore need
a comparison between a block of spins and its distant surroundings with a rate
of decay as close to $m$ as we like, and not just with some positive
rate. The surroundings will be a whole time slice of the torus. Every single
configuration on such a slice has a tiny probability, which tends to zero with the lattice
spacing. So we have to control ratios of probabilities, uniformly over all
events (Theorem~\ref{thm:exterior}).

\emph{From the count to the particles.} The count holds on the lattice and
on a torus. In Section~\ref{sec:spectral} we compare the translated packets
with observables on the torus and pass to the limit. Then all masses
below $2m$ are isolated. Since the spin field reaches the bottom of the spectrum
(Theorem~\ref{thm:bulk}), it creates a particle of mass $m$, and part~(c)
follows. Once the particles are isolated, the
classical construction of Haag and Ruelle~\cite{Haag,Ruelle} gives the
scattering states.

Section~\ref{sec:bulk} contains the scaling limits and
Section~\ref{sec:exterior} the comparison with a distant boundary. We count
the states in Section~\ref{sec:cylinder} and deduce
Theorem~\ref{thm:main} in Section~\ref{sec:spectral}. In
Section~\ref{sec:discussion} we list open problems. The appendices contain
some longer proofs that can be skipped at a first reading.

\section{The spin field and the bottom of the spectrum}\label{sec:bulk}

Above all, the later sections need one fact from this section: the spins see
the true gap. Their correlations decay at the rate $m$, and $m$ is the bottom of the
spectrum of the whole theory above the vacuum. On the way we add the magnetic
field in the thermal regime.

We work in one of the two regimes of Section~\ref{sec:intro}, with $u$ fixed.
We write $\E_R$, $\Pp_R$ and $\Cov_R$ for expectation, probability and
covariance in the infinite-volume lattice law that belongs to the scale $R$. In the thermal
regime all limits are taken along $\beta\uparrow\beta_c$, and ``$R$ large'' means that $\beta$ is
close to $\beta_c$.
The random variable $X_R(f)$ is called the \emph{smear} of the spins with the
test function $f$. The letters $C,c$ denote positive constants. They may change from line to
line and may depend on $u$, but not on $R$. We write $a\asymp b$ if $a/b$ lies
between two such constants, and $a\vee b$ for the maximum. The maximum norm is
$|i|_\infty$, and $Q_l(x)$ is the lattice cube of radius $l$ about $x$ in this norm.

Two properties of ferromagnets are used throughout. Increasing functions of
the spins have nonnegative covariance (\emph{positive association}), and the
law increases stochastically when we raise the field or fix a spin to plus.
Both remain true after any further spins have been fixed.

The infinite-volume law is unique in both regimes, including for inhomogeneous fields.
This follows from \cite[Theorem 1.1]{DSS} and
\cite[Corollary 1.5 and Proposition B.1]{ADS}; see Appendix~\ref{app:joint}.

\begin{theorem}\label{thm:bulk}
The fields converge in law on $\mathcal S'(\R^3)$ and in joint
Schwartz moments to a non-Gaussian Euclidean invariant,
reflection-positive field $X$. Its mean is constant and for real
Schwartz tests
\begin{align}
 \log \E\exp\{X(f)-\E X(f)\}
 &\le C\int_{\R^3\times\R^3}
 \frac{|f(x)f(y)|}{|x-y|^{2\Delta}}\,dx\,dy,\label{eq:proxy}\\
 \Var X(f)&\le C\|f\|_2^2 .\label{eq:variance}
\end{align}
Here $1/2<\Delta<3/4$ is the critical spin dimension.
In the reflection-positive Hilbert space $\cH$ let $H$ generate
positive time translations $e^{-tH}$, and let $\Omega$ be the class of the
constant~$1$. The constants form the
entire vacuum space. The gap
$m=\inf\spec(H|_{\Omega^\perp})$ is positive and finite, and is
the lower edge of the union of the spectral supports of the
centered linear positive-time smears.
\end{theorem}

The bound \eqref{eq:proxy} controls all moments of the field, and we use it for
the reconstruction in Section~\ref{sec:reconstruction}. A positive-time smear is a variable
$X(f)$ whose test function is supported at positive times. The last statement
of the theorem therefore says that the spin field itself reaches the bottom of
the spectrum. This will give the positive residue $Z$ in
Section~\ref{sec:residue}.

\subsection{Inputs and uniform bounds}\label{sec:inputs}
We collect the inputs from the earlier papers. On a first reading, the
definition of $A_l$ and the bounds \eqref{eq:lattice} are enough. They say that on
the scale $R$ the covariances decay exponentially, at some positive rate that
does not depend on $R$.

Up to a constant, the average of the critical two-point function over a cube is
\[
 A_l=l^{-3}\sum_{i\in Q_l(0)}G_{\beta_c}(i)\qquad(l\ge1).
\]
We use the critical limit of \cite[Theorem 1.1]{Huang} and the scale
comparisons in \cite[Section 2]{Mag} and \cite[(1.3)--(1.5)]{Therm}.
In particular
\[
 s_l\asymp l^3\sqrt{A_l},\qquad
 G_{\beta_c}(i)\asymp A_{1\vee |i|_\infty},\qquad
 c(L/l)^{p_-}\le A_l/A_L\le C(L/l)^{p_+}\quad(1\le l\le L)
\]
for some $0<p_-\le p_+<3/2$. For the thermal regime we use
\cite[Proposition 3.3, Theorem 7.1 and (8.1)]{Hot}, for $\beta$ close enough
to $\beta_c$. They give
\[
 \chi\asymp R^3 A_R,\qquad
 G_\beta(i)\le C A_R e^{-c|i|/R}\quad(|i|\ge R).
\]
Below the correlation length the magnet looks critical, and the proof of \eqref{eq:localtest}
will use this: for each prescribed small $\delta>0$ we have
\begin{equation}\label{eq:stable}
  0\le G_{\beta_c}(i)-G_\beta(i)\le\delta A_{|i|_\infty}
 \quad (1\le |i|_\infty\le c_\delta R),
\end{equation}
because for every sufficiently small tolerance $\delta$ the first distance at
which this bound fails is comparable to $\xi$. On the magnetic
axis \eqref{eq:stable} is automatic.

The two normalizations are therefore comparable, since in the thermal regime
\[
 S^2=R^3\chi\asymp R^6A_R\asymp s_R^2 .
\]

A field can only lower the covariance: by \cite[Corollary 1.3]{DSS} and free exhaustion,
that is, a limit of finite boxes without boundary spins, we have
$0\le\Cov(\sigma_i,\sigma_j)\le G_\beta(i-j)$ in all fields. In the thermal
regime the mean vanishes at zero field, and its derivative in the field is a row sum of covariances, which is
at most $\chi$. Since $h=u/S$ and $S^2=R^3\chi$, we obtain
\[
 |\E_R\sigma_i|\le |h|\chi=\frac{|u|\chi}{S}=\frac{|u|S}{R^3}.
\]
On the magnetic axis we use \cite[Theorem 1.2 and (2.3)]{Mag}
for the covariance and the mean. Thus in both regimes
\begin{equation}\label{eq:lattice}
 |\E_R\sigma_i|\le C S/R^3,\qquad
 0\le\Cov_R(\sigma_i,\sigma_j)\le C A_R e^{-c|i-j|/R}
       \quad (|i-j|\ge R).
\end{equation}
For $|i-j|<R$ we use the critical bound. A row sum of the covariance
is then at most $C R^3 A_R$, and by the convolution inequality
\[
 \Var X_R(f)\le \frac{CR^3A_R}{S^2}\sum_i f(i/R)^2
 \le \frac{C}{R^{3}}\sum_i f(i/R)^2 .
\]
The right side converges to $C\|f\|_2^2$, and this gives \eqref{eq:variance} in the limit.

A tilt of the lattice law by $e^{tX_R(f)}$ only changes the field, so the covariances are still at most $G_\beta(i-j)$. This gives \eqref{eq:proxy} in the limit, uniform integrability of every fixed
product of smears, and the freedom to use test functions that converge in Schwartz space (Appendix~\ref{app:joint}).

\subsection{Adding the field}\label{sec:addfield}
On the magnetic axis, convergence and non-Gaussianity are
\cite[Theorem 1.1]{Mag}. In the thermal regime at zero field we use
\cite[Theorem 1.1]{Hot} and denote the limit by $X^0$. It remains to switch on
the field, and here we follow the local tilt argument in \cite[Section 9]{Hot}.
By spin reversal we may take $u\ge0$.

We first add the field in a finite region. For this we choose a smooth radial cutoff $\eta_M$
between zero and one, which equals one on the ball of radius $M$ and zero
outside the ball of radius $2M$. With the applied field $u\eta_M(i/R)/S$, the
lattice law is the zero-field law tilted by the normalized exponential of
$uX_R(\eta_M)$. At fixed $M$, the exponential moment bounds therefore give
convergence to the same tilt of $X^0$. This also holds if $u$ varies and
converges to a finite value.

To remove the cutoff, let $f$ be supported in the ball of radius $L<M-1$.
We couple the law with cutoff and the homogeneous law in increasing order, so the
expected difference of two coupled spins is the difference of their means. This
difference is the integral of the derivative in the additional field, first for a finite
region and then by exhaustion. The expected absolute difference of the
two smears is therefore at most
\[
 \frac{u}{S^2}\sum_i |f(i/R)|
         \sum_{|j|>MR}G_\beta(j-i)
 \le C_{f,u}e^{-c'(M-L)}.
\]
This is uniform in $R$, so the joint characteristic functions of the smears converge. The
uniform bounds of Section~\ref{sec:inputs} extend the convergence to Schwartz tests and give
continuity at zero. By the continuity theorem on the space of tempered
distributions \cite[Theorem 2.3]{BDW}, the fields converge in law to a random distribution
$X$, and by the same bounds the moments converge.

The limit inherits the Euclidean invariance of $X^0$ and the reflection
positivity of the homogeneous lattice. At short distances the field $u$ does not matter: under dilation by $b$ its effect on a smear is
at most $b^\Delta|u|\,\|f\|_1$, which tends to zero with $b$. So $X$ has the same short-distance limit as $X^0$, a nonzero multiple of the
non-Gaussian critical field \cite[Theorem 1.1]{Hot}, and $X$ is not Gaussian. The estimate is in Appendix~\ref{app:joint}. We also check there
that not all linear positive-time smears vanish in~$\cH$.

\subsection{Identifying the gap}\label{sec:gap}
We show that every observable decays at least as fast as the spin itself. The
spin therefore sees the gap.

A \emph{local observable} is a function of finitely
many smears with real, smooth and compactly supported tests. We take the complex span of
the bounded Lipschitz local observables at positive times, with the form
$\E[\overline{\Theta F}\,G]$, where $\Theta$ is time reflection. When
we divide out the null vectors and complete, we obtain $\cH$, and $\Omega$ is the
vector of the constant one. Translation by $t\ge0$ in time acts as a positive contraction $e^{-tH}$ with $H\ge0$, and linear smears belong to
$\cH$ by truncation (Appendix~\ref{app:joint}).

To compare with linear smears, let $F,G$ be two real Lipschitz local
observables on the lattice. Let $a_i,b_j\ge0$ be the sums of the absolute
smear coefficients of $F$ and $G$, times the corresponding Lipschitz
constants. The linear functions $F^+=\sum_ia_i\sigma_i$ and
$G^+=\sum_jb_j\sigma_j$ dominate $F$ and $G$ in the sense that $F^+\pm F$ and
$G^+\pm G$ are increasing. By positive association,
\[
 \Cov_R(F^++F,\,G^++G)\ge0,\qquad \Cov_R(F^+-F,\,G^+-G)\ge0,
\]
and the same holds with opposite signs. We add the inequalities in pairs and obtain
\[
 |\Cov_R(F,G)|\le\Cov_R(F^+,G^+)=\sum_{i,j}a_ib_j\Cov_R(\sigma_i,\sigma_j).
\]

By \eqref{eq:lattice}, the reflected pairing of a
centered local observable with its translate by a large time $t$ is therefore
$O_F(e^{-ct})$, and the exponent $c$ does not depend on the observable. We treat real and imaginary
parts separately. The diagonal pairings are Laplace transforms of positive
spectral measures. Since the centered observables are dense in $\Omega^\perp$,
the vacuum is simple and $H\ge c$ on $\Omega^\perp$.

It remains to show that the spin reaches the gap. We majorize the absolute smear weights of
$F$ by a single nonnegative smooth function $g$ with compact support at
positive times, and we reflect it on the other side. The same argument
bounds the diagonal pairing of the centered $F$ by that of the
centered smear $X(g)$, up to a fixed factor. So every lower bound for the spectrum
on the centered linear smears holds on all of $\Omega^\perp$. The
converse is clear, because linear smears are limits of their truncations.
Finally, the gap is finite, because there is a nonzero centered linear vector by
Appendix~\ref{app:joint}. This proves Theorem~\ref{thm:bulk}.

\section{Uniform comparison with a distant boundary}\label{sec:exterior}

We need a decay estimate with rates arbitrarily close to the
mass $m$. In Section~\ref{sec:cylinder} the distant event will be the configuration of a whole time
slice of spins, and the probability of such an event tends to zero with the
lattice spacing. An additive error is useless for events of this kind. We therefore bound the
ratio of probabilities, uniformly over all events.

\begin{theorem}\label{thm:exterior}
Fix $b>0$ and $0<\nu<m$. Let $B\subset Q_{bR}(x)$ and let $U$
lie at Euclidean distance at least $dR$ from $x$. For any events
$\mathcal E,\mathcal E'$ on $B,U$ respectively with positive probabilities,
\[
 \left|\log\frac{\Pp_R(\mathcal E\cap \mathcal E')}{\Pp_R(\mathcal E)\Pp_R(\mathcal E')}\right|
      \le C_{b,\nu} e^{-\nu d}
\]
for all sufficiently large $R$ and $d$, with thresholds independent
of the sets. In particular this applies to every assignment on the
boundary of a finite box.
\end{theorem}

For the proof we use the pin estimates and the two separating layers of
\cite[Sections 3 and 6]{Mag} and \cite[Section 8]{Hot}. We give the argument
for both regimes, with the field in the interior and with arbitrary events
far away.

The plan is as follows. We know the exact rate $m$ only for smooth averages of
the spins, by Theorem~\ref{thm:bulk}, but Theorem~\ref{thm:exterior} is about
sharp events. We go from one to the other in three stages. To \emph{pin} spins means
to fix them, and here we pin all spins of a block to the same sign. First we
compare an average with an average, then an average with a pinned block, and
finally a pinned block with a pinned block. The inequality \eqref{eq:localtest}
leads from each stage to the next, because it bounds the effect of a pinned block
by a covariance with the average spin of the block.

In Section~\ref{sec:smearstopins} we go through the three stages at one fixed
distance at a time, for $R$ large depending on the distance. In
Section~\ref{sec:propagation} we combine many steps of one fixed length, and so we
reach all distances with the same threshold for $R$. By monotonicity, constant pins
then control all other events.

\subsection{Two conditioning estimates}\label{sec:conditioning}
We write the effect of a pin as a covariance with an increasing function, so that
positive association applies. For a real increasing local function $F$ and a finite set $B$ off
its support, let $B\pm$ be the event that all spins of $B$ are $\pm1$, and put
\[
 D(F,B)=\E_R[F\mid B+]-\E_R[F\mid B-],\qquad
 W_B^+=\frac{\one_{B+}}{\Pp_R(B+)},\qquad
 W_B^-=-\frac{\one_{B-}}{\Pp_R(B-)} .
\]
So $D(F,B)$ is the range of the mean of $F$ given the spins in $B$. It
increases when we enlarge $B$ away from the support of $F$. The
two functions $W_B^\pm$ are increasing. Moreover,
\[
 \Cov_R(F,W_B^+)=\E_R[F\mid B+]-\E_RF,\qquad
 \Cov_R(F,W_B^-)=\E_RF-\E_R[F\mid B-],
\]
so $D(F,B)$ is the sum of these two covariances.

The next estimate says that on average we do not increase the range when we condition on
further spins. It holds with any other spins fixed, also on the
cylinders of Section~\ref{sec:cylinder}. For $A$ disjoint from $B$ and the support of $F$,
\begin{equation}\label{eq:pins}
 \E_R D(F,B\mid \sigma_A)\le D(F,B).
\end{equation}
Indeed, the mean of $F$ given $B+$ and $\sigma_A$ is increasing in
$\sigma_A$. Its average over the law of $\sigma_A$ given $B+$ is therefore at least its average
over the unconditional law. For $B-$ the comparison is reversed, and we subtract.

We use \eqref{eq:pins} in the following way. Suppose we reveal a sequence of
disjoint patches of spins away from the support of $F$. The conditional mean of $F$ is then a
martingale. Its increment at the patch $B$ is bounded by the range
conditional on the earlier patches, so by \eqref{eq:pins} its mean absolute
value is at most $D(F,B)$. This is the pin inequality used in
\cite[Section 3]{Mag}.

Later we will meet sums of products of two increments, in which we can average only one of
the two factors. For the other we often use the \emph{ratio estimate} \cite[Corollary 14.10]{Huang}.
Suppose that the diameter of a set, divided by its distance to a second set, is
bounded. Then the ratio of any joint assignment probability to the product of
its marginals lies between two positive constants that
depend only on this bound. This holds with arbitrary other pins,
with signed fields of finite support, and with ferromagnetic couplings at most
critical on subgraphs of the cubic lattice. For a homogeneous field
on the infinite lattice we take free exhaustion and use uniqueness.
For example, $\E_R[|W_B^\pm|\mid \sigma_A]$ is uniformly bounded
when the distance from $A$ to $B$ is at least a fixed fraction of the diameter of $B$.

The second estimate leads from averages to pins. It says that the effect of a
pinned block is controlled by the covariance with its average spin, up to a small part of
the effect of a larger block. For $B=Q_a(z)$ let $LB=Q_{La}(z)$ and
\[
 \bar\sigma_B=\frac{1}{|B|\sqrt{A_a}}\sum_{i\in B}\sigma_i .
\]
An average can replace a pinned block because of saturation. If we tilt the law by
$e^{\pm t\bar\sigma_B}$ with a large fixed $t$, that is, if we put a homogeneous field on $B$ that is
strong in the natural unit of the block, then the spins outside $LB$ react almost as they do to
the pins $B\pm$, with an error that tends to zero as $t$ grows. This gives the first term in \eqref{eq:localtest}. By positive association, the effect of the tilt on $F$ is at most
a constant times $\Cov_R(F,\bar\sigma_B)$, up to another small error of the same kind, and this gives the second term.

We fix the large integer $L$ in \cite[Lemma 2.3]{Therm}. For each $\eta>0$ there are
$K<\infty$ and $\alpha_0>0$ such that for $a=\lfloor\alpha R\rfloor$,
$0<\alpha\le\alpha_0$ fixed and $R$ sufficiently large,
\begin{equation}\label{eq:localtest}
 D(F,B)\le\eta D(F,LB)+K\Cov_R(F,\bar\sigma_B)
\end{equation}
for every increasing $F$ supported outside $LB$. The constant $K$ depends on $\eta$, but it does not depend on how small
we choose $\alpha$ later. We prove \eqref{eq:localtest} in
Appendix~\ref{app:localtest}. There we remove the field on $LB$, apply
\cite[Lemma 2.3]{Therm}, and restore the field.

\begin{remark}[Versions of the critical construction]\label{rem:versions}
Our numbers for \cite{Huang} refer to its second version, and \cite{Therm} uses the
first one. Appendix~\ref{app:localtest} gives the corresponding numbers.
\end{remark}

\subsection{From smears to constant pins}\label{sec:smearstopins}

First we replace the large block in \eqref{eq:localtest} by small ones.
Suppose $F$ is supported outside the cube of radius $4La$ about $z$. The
boundary of the cube of radius $3La$ separates this support from $LB$. We
partition this boundary into at most $C_L$ patches of diameter at most $a$ in maximum norm, and
we reveal them one after the other. Given the spins on the
boundary, $F$ and $W_{LB}^\pm$ are independent. Hence
\[
 \Cov_R(F,W_{LB}^\pm)=\sum_{\text{patches}}\E_R[\,\delta F\cdot\delta W\,],
\]
where $\delta F$ and $\delta W$ are the increments of the two conditional
means at the patch. The increments $\delta W$ are bounded by the ratio estimate. For $\delta F$ we use
\eqref{eq:pins}, and then we enlarge the patch to a cube of radius $a$ about one
of its sites. This gives
\begin{equation}\label{eq:patch}
 D(F,LB)\le C_L\max_{|w-z|_\infty=3La}D(F,Q_a(w)).
\end{equation}
The same proof works for any other fixed ratio of the two radii, with a
constant that depends on the ratio. We now choose $\eta$ in
\eqref{eq:localtest} so small that $\eta C_L\le 1/4$.

For the three stages of the plan we need three functions of the distance. We write $B_z=Q_a(z)$, and at separated
centers we define
\begin{align*}
 J_0(z)&=\Cov_R(\bar\sigma_{B_0},\bar\sigma_{B_z}) &&\text{(average against average)},\\
 J_1(z)&=D(\bar\sigma_{B_0},B_z) &&\text{(average against pin)},\\
 J_2(z)&=\max_{\pm} D(W_{B_0}^\pm,B_z) &&\text{(pin against pin)}.
\end{align*}
For $|z|\ge R/2$ these are uniformly bounded if $\alpha$ is small. This follows
from the ratio estimate and $\E_R|\bar\sigma_{B_0}|\le C_\alpha$, which holds
by \eqref{eq:lattice} and the variance bound.

The smooth field controls $J_0$, and we want to control $J_2$. To go from $J_0$ to $J_1$ and from $J_1$ to $J_2$, we put $q=C_*\alpha$, where the constant $C_*$ depends only on $L$ and is so large that the displacements in
\eqref{eq:patch} are at most $qR$ in Euclidean norm. For $|z|\ge R$, the
estimates \eqref{eq:localtest} and \eqref{eq:patch} give
\begin{align*}
 J_1(z)&\le\tfrac14\sup_{|w-z|\le qR}J_1(w)+KJ_0(z),\\
 J_2(z)&\le\tfrac14\sup_{|w-z|\le qR}J_2(w)+KJ_1(z).
\end{align*}
In the second line we have used that
\[
0\le\Cov_R(W_{B_0}^\pm,\bar\sigma_{B_z})\le D(\bar\sigma_{B_z},B_0)=J_1(z).
\]
Here the covariance is one of the two terms that add up to $D$, and the
last equality follows from translation and reflection symmetry. The factor $\frac14$ makes
the recursion contract, so $J_2$ will inherit the decay of $J_0$.

Next we show that the smooth field decays at the rate $m$: for every fixed $s\ge1$,
\begin{equation}\label{eq:smoothtail}
 \limsup_{R\to\infty}\sup_{|z|\ge sR}J_0(z)
              \le C_\alpha e^{-ms}.
\end{equation}
By positive association we may replace the two averages by smooth nonnegative bumps. In the
limit, the covariance of the bumps is a matrix element of $e^{-tH}$ on $\Omega^\perp$, at a
time $t$ that differs from their distance by a constant, so it decays at the rate $m$ by
Theorem~\ref{thm:bulk} (Appendix~\ref{app:localtest}).

Now we can iterate. We choose $\alpha$ so small that $q<1/2$ and $e^{mq}<2$, and we put
\[
 \mathcal J(s)=\limsup_{R\to\infty}\sup_{|z|\ge sR}\max\big(J_2(z),4KJ_1(z)\big)
 \qquad (s\ge1/2).
\]
This function does not increase in $s$. Since $KJ_1=\frac14(4KJ_1)$, the two
inequalities and \eqref{eq:smoothtail} give, for $s\ge1$,
\[
 \mathcal J(s)\le \tfrac14\mathcal J(s-q)+\tfrac14\mathcal J(s)+C_\alpha e^{-ms}
 \le \tfrac12 \mathcal J(s-q)+C_\alpha e^{-ms}.
\]
We multiply by $e^{ms}$. Since $\frac12e^{mq}<1$, we can iterate down to
$s<1$ and find $\mathcal J(s)\le C'_\alpha e^{-ms}$. So for each large
\emph{fixed} $s$, and for all sufficiently large $R$ depending on $s$,
\begin{equation}\label{eq:pinsharp}
 \sup_{|z|\ge sR}J_2(z)\le C''_\alpha e^{-ms}.
\end{equation}
The constant does not depend on $s$, but the threshold for $R$ does. So for a given $R$ we know this decay only up to some
distance, whereas Theorem~\ref{thm:exterior} needs it at all distances, with one threshold for $R$. We therefore fix one large $s$ and iterate over
many steps of length about $sR$.

\subsection{Propagation to an arbitrary exterior}\label{sec:propagation}

One step leads from the block $B_0$ to blocks $B_z$ at a distance of about $sR$. We use two
separating layers for it, for the following reason. When we reveal a layer
patch by patch, a covariance becomes a sum of products of two increments. We can
average only one of the two factors, and for the other we need a bound that holds
whatever spins were revealed before. The sharp bound \eqref{eq:pinsharp} holds
without such extra pins, so by \eqref{eq:pins} it controls an increment only on
average. In the first layer we use it for the factor that belongs to $B_0$. This gives
the small factor $e^{-ms}$, but the uniform bound for the other factor contains a large
ball in place of the small block $B_0$. The second layer leads back from the ball to
small blocks, and there we lose only a power of $s$ (Figure~\ref{fig:layers}).

We choose $0<\rho<1/4$ with $\nu(1+2\rho)<m$ and consider the two \emph{spherical layers}
\[
 \{sR\le|z|<sR+1\}\qquad\text{and}\qquad
 \{(1+\rho)sR\le|z|<(1+\rho)sR+1\}.
\]
Each of them separates the lattice, because $|z|$ changes by at most one between nearest
neighbors. Let $E$ be the ball up to and including the first layer. A grid of cubes partitions
each layer into at most $C_\alpha s^3$ patches, each contained
in a cube of radius $a$ centered at one of its sites.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>={Stealth[length=2.4mm]}]
\fill[accBfill!45] (0,0) circle (1.35);
\draw[inkM,thin,dashed] (1.62,0) circle (1.35) (1.62,0) circle (1.62);
\draw[accB,line width=1.6pt] (0,0) circle (1.35);
\draw[accA,line width=1.6pt] (0,0) circle (1.62);
\filldraw[fill=inkD,draw=inkD] (-0.11,-0.11) rectangle (0.11,0.11);
\filldraw[fill=accA,draw=inkD] (1.51,-0.11) rectangle (1.73,0.11);
\filldraw[fill=white,draw=inkD] (3.13,-0.11) rectangle (3.35,0.11);
\draw[inkD,line width=0.9pt,->] (0.2,0) -- (1.44,0);
\draw[inkD,line width=0.9pt,->] (1.8,0) -- (3.06,0);
\draw[inkD,line width=0.9pt,->] (3.42,0) -- (4.68,0);
\node at (5.05,0) {$\cdots$};
\node at (-0.35,-0.28) {$B_0$};
\node at (2.0,-0.32) {$B_z$};
\node[accB] at (-0.62,0.62) {$E$};
\filldraw[fill=white,draw=inkD] (7.0,-1.75) .. controls (6.5,-0.8) and (7.3,0.4) .. (6.8,1.75) -- (8.8,1.75) -- (8.8,-1.75) -- cycle;
\node at (7.9,0) {$U$};
\node[accB,left,align=right] at (-1.95,0.75) {first layer:\\gain $e^{-ms}$};
\draw[accB,thin] (-1.95,0.75) -- (-1.2,0.62);
\node[accA!75!black,left,align=right] at (-1.95,-0.75) {second layer:\\back to a small block};
\draw[accA,thin] (-1.95,-0.75) -- (-1.46,-0.7);
\end{tikzpicture}
\caption{One step of the iteration. The first layer compares the block $B_0$ with the ball $E$ and gains the factor $e^{-ms}$, up to a power of~$s$.
The second layer leads from the large ball $E$ back to small blocks $B_z$, and it costs only a power of $s$. We repeat the step around $B_z$ until we are close to the
far set~$U$.}
\label{fig:layers}
\end{figure}

\emph{One step.} Let $F$ be increasing and supported at distances at least $2sR$. We show
that
\begin{align*}
 D(F,B_0)&\le C_\alpha s^3e^{-ms}D(F,E),\\
 D(F,E)&\le C_{\alpha,\rho}s^3\max_{z\text{ on the second layer}}
                                      D(F,B_z).
\end{align*}
For the first bound we reveal the first layer and compute the covariance of $F$ with
$W_{B_0}^\pm$ as a sum over the patches. All conditional means of $F$ are averages of
$\E_R[F\mid\sigma_E]$, so its increments are at most $D(F,E)$. The increments of the conditional mean of
$W_{B_0}^\pm$ have mean absolute value at most $J_2(z)$, by \eqref{eq:pins}
and enlargement of the patch, and we use \eqref{eq:pinsharp}.

For the second bound we reveal the second layer and compute the covariance of $F$ with
$W_E^\pm$. Now the two factors change their roles. The increments for $W_E^\pm$ are
bounded in terms of $\rho$ by the ratio estimate, since the distance from $E$ to the second layer is a fixed
fraction of the diameter of $E$. For $F$ we use the mean absolute
estimate, as in \eqref{eq:patch}.

Together the two bounds give a factor $C_{\alpha,\rho}s^6e^{-ms}$. Since
$\nu(1+2\rho)<m$, we can choose $s$ so large that
\[
 D(F,B_0)\le e^{-\nu(1+2\rho)s}\max_{z\text{ on the second layer}}D(F,B_z)
\]
for all $R$ that are large enough for this fixed $s$.

\emph{Many steps.} By translation the last bound holds around every center, and each step moves
the center by at most $(1+2\rho)sR$. Let $F=W_U^\pm$ for a finite set $U$ at
distance at least $dR$ from zero, with $d\ge 2s$. We can iterate
\[
 k=\left\lfloor\frac{d-2s}{(1+2\rho)s}\right\rfloor
\]
times, since before each step the center has distance at least $2sR$ from $U$. At the remaining
centers $D(F,B_z)$ is bounded by a constant. This follows from the ratio estimate for
the small cube $B_z$, whatever the size of $U$. Now
$k(1+2\rho)s\ge d-2s-(1+2\rho)s$, so for the fixed $s$ we obtain
\[
 D(W_U^\pm,B_0)\le C_{\nu} e^{-\nu d}.
\]
If we start from a set in $Q_{bR}(0)$ instead, we enlarge it to this cube and use
one additional separating cube boundary of radius $\lceil 3(b+1)R\rceil$,
as in \eqref{eq:patch}. This costs a constant and a bounded shift of $d$.

Finally we pass from constant pins to all events by monotonicity. For two
assignments $i\ge i'$ on $B$, the ratio of their joint probabilities with an
assignment $j$ on $U$ is increasing in $j$. The two constant assignments
$j=\pm$ are therefore the extreme cases, and the last bound controls them. We
carry this out in Appendix~\ref{app:localtest}, and this proves
Theorem~\ref{thm:exterior}.

\section{Counting states on a spatial two-torus}\label{sec:cylinder}

We fix one of the scaling limits of Theorem~\ref{thm:bulk}, with gap $m$, and
count all eigenvectors of the transfer matrix on a spatial torus, regardless of
their matrix elements against the spin. The proof has four parts. After a time of
order $\log w$ only the vacuum is visible in the trace of the transfer matrix
(Lemma~\ref{lem:cyltrace}). Every excitation on the torus costs almost $m$ or more
(Lemma~\ref{lem:cylgap}). These two facts show that the number of states of energy
at most $y<2m$ grows by a factor of at most about four when we double both spatial
periods (Section~\ref{sec:doubling}). We iterate this, and so the number of states grows
at most like the area. To pass from traces to numbers of states, we use the \emph{filter}, a polynomial
in $e^{-E}$ that is close to one for $E$ below a threshold and close to zero
a little above it.

The trace argument follows the doubling
method of \cite[Section~6]{Othree} and \cite[Sections~3--4]{JK}, and we prove every step here.
Two points are new. We have to double two spatial periods, one after the
other, and on the way we meet tori with very different side lengths, so we
first prove a mixing estimate that is uniform in these aspect ratios. The second point is the sharp gap
on the torus. It comes from a monotone eigenfunction and a single use of the bulk estimate, at
nearly the full separation.

\subsection{Transfer matrix and stationary law}\label{sec:transfer}

Lengths are in units of $R$ lattice steps unless we say otherwise. Let
$w_1,w_2\ge1$ be integers. A \emph{row} is a configuration of spins on the spatial torus
$\Lambda=(\Z/w_1R\Z)\times(\Z/w_2R\Z)$, in lattice coordinates. We write
$\beta,h$ for the coupling and field on the chosen sequence. For
rows $s,s'$ we set
\[
 V(s)=\beta\sum_{\{i,j\}\subset\Lambda:\,i\sim j}s_i s_j
                +h\sum_{i\in\Lambda}s_i,\qquad
 T(s,s')=\exp\left(\tfrac12 V(s)+\beta\sum_{i\in\Lambda}s_i s'_i+
                          \tfrac12 V(s')\right).
\]
All periods used below have at least three sites. The symmetric
matrix $T$ is positive definite, since it is a positive diagonal
congruence of a tensor power of the two-spin matrix with eigenvalues
$e^\beta\pm e^{-\beta}$. Let $\lambda$ be its simple Perron root
and $\Omega_{R;w_1,w_2}$ the strictly positive unit eigenvector in counting measure. We
write $\Omega$ for this vector as long as $R,w_1,w_2$ are fixed, and define
\begin{align*}
 H_{R;w_1,w_2}&=-R\log(T/\lambda), & \mathcal R_{w_1,w_2}(t)&=\Tr e^{-t H_{R;w_1,w_2}},\\
 P(s,s')&=\frac{\Omega(s')T(s,s')}{\lambda\Omega(s)}, & \pi(s)&=\Omega(s)^2 .
\end{align*}
So one lattice step in time is $T/\lambda=e^{-H/R}$, and the vacuum $\Omega$ has energy zero. We
suppress $R$ in the traces and transition probabilities.
On the square torus we write $H_{R,w}=H_{R;w,w}$ and $\Omega_{R,w}=\Omega_{R;w,w}$.
Let $N_{R,w}(y)$ be the number of eigenvalues of $H_{R,w}$ that are at most $y$,
with multiplicity and with the simple vacuum at zero when $y\ge0$.

\begin{theorem}\label{thm:count}
For each $0<y<2m$ there are $C_y,R_y,w_y$ such that
\[
 N_{R,w}(y)\le C_y w^2
 \qquad (R\ge R_y,\quad w=2^j\ge w_y,\ j\in\N).
\]
\end{theorem}

We use the spins on the infinite cylinder $\Z\times\Lambda$. Let $\bm\sigma_j$ be the row at
the lattice time $j\in\Z$. The stationary chain of rows with kernel $P$ and
law $\pi$ is reversible, because a path $s_0,\ldots,s_l$ has the probability
\[
 \Omega(s_0)\,\Omega(s_l)\prod_{i=1}^l\frac{T(s_{i-1},s_i)}{\lambda}.
\]
This formula also shows that the chain has the conditional laws of the Ising model. Since
$(T/\lambda)^l$ converges to the projection onto $\Omega$, free exhaustion gives the same law. Positive association and
monotonicity under pinning therefore hold on the cylinder, even after finitely
many spins are fixed. For an integer $t\ge1$, the partition
function of the box with the three periods $w_1,w_2,t$ is
\begin{equation}\label{eq:cylZ}
 \mathcal Z(w_1,w_2,t)=\lambda^{Rt}\mathcal R_{w_1,w_2}(t).
\end{equation}
It does not change when we permute the three periods.

\subsection{Separating large sets by patches}\label{sec:patches}

Theorem~\ref{thm:exterior} compares a set of bounded size with its distant surroundings. Here
both sets may be large, for example two rows of the cylinder. We cut them into patches and
pay a factor for the number of patches.

We consider the cylinder or the bulk lattice. Let $A,B$ be finite sets
separated by a finite layer $\Gamma$, so that the spins on $A$ and on $B$ are
independent given those on $\Gamma$. We partition $A$ and
$\Gamma$ into $p$ and $q$ patches, respectively, each in a cube of radius
$R$ in lattice units about a site of the patch. We assume two things. In the proof, (i) keeps one factor in a sum of products
bounded, and (ii) makes the other one small.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item About the center of each patch of $A$ there is an embedded lattice cube of radius $4R$ that is
disjoint from $\Gamma$ and $B$.
\item About the center of each patch of $\Gamma$ there is an embedded lattice cube of radius
$\lfloor dR\rfloor$ that is disjoint from $A\cup B$, for some large $d$.
\end{enumerate}
In the interior of such a cube the law has the ordinary lattice specification. Then for any fixed
$0<\nu<m$, once $R,d$ are sufficiently large,
the joint probability of assignments $a,b$ satisfies
\begin{equation}\label{eq:cylseparate}
 \left|\log\frac{\Pp(A=a,B=b)}{\Pp(A=a)\Pp(B=b)}\right|
 \le C_\nu p q e^{-\nu d}
 \qquad\text{if } C_\nu q e^{-\nu d}\le \tfrac12 .
\end{equation}
Here $A=a$ abbreviates the event that the spins on $A$ equal $a$.

The proof is in Appendix~\ref{app:localtest}, and the idea is the following. By monotonicity, it is
enough to look at the two constant assignments on $B$. We reveal $\Gamma$ patch by
patch and write the covariance of an event on one patch of $A$ with the event on
$B$ as a sum over the patches of $\Gamma$. By (i) and the ratio estimate, the factor
that belongs to $A$ stays bounded. By (ii), each patch of $\Gamma$ lies in a large
cube without pinned spins, and Theorem~\ref{thm:exterior} in this cube makes the
other factor small.

We use \eqref{eq:cylseparate} in the next two lemmas. The first of them compares the
cylinder with the bulk. It is needed only for
Proposition~\ref{prop:allshells}, where we put vectors of the limiting theory on
the torus.

\begin{lemma}\label{lem:compare}
On the square cylinder of width $w$, suppose a bounded observable
$G$ lifts to a box of coordinate spans at most $2w/3$.
Then for the same lift in the bulk,
\[
 |\E_{\rm cyl}G-\E_{\rm bulk}G|
       \le C e^{-cw}\|G\|_\infty
\]
for all sufficiently large $R,w$. The same comparison holds for
the fully periodic cube of side $w$.
\end{lemma}

\begin{proof}
In the bulk, we enclose the lift in the cube of radius $0.35w$ about
a nearest lattice center. Let $A$ be this inner cube, and let $\Gamma$ and $B$ be
the lattice boundaries of the concentric cubes of radii $0.40w$
and $0.45w$, with all radii rounded down in lattice units.
We may take $d=w/40$, and with a grid partition $p=O(w^3)$ and $q=O(w^2)$. By
\eqref{eq:cylseparate}, the bulk marginal
on $A$ then agrees with the law on $A$ under every assignment on $B$, up to an exponentially
small relative error.

The outer cube embeds in either periodic geometry. Given the
spins on its boundary $B$, the conditional law inside is the same as in the bulk. We
average over the boundary spins.
\end{proof}

\subsection{Trace and sharp gap}\label{sec:trace}

We now show that after a time of order $\log w$ only the vacuum contributes to the
trace. A time of this order is enough, because the number of patches in
\eqref{eq:cylseparate} is only a power of $w$. It is also short enough for the
filter in the proof of Theorem~\ref{thm:count}. This polynomial has degree at most
$\sqrt w$, so it sees the trace only at times much shorter than $w$. The tori may be long and
thin, because in Section~\ref{sec:doubling} the short time also appears as a
spatial period.

\begin{lemma}\label{lem:cyltrace}
For a sufficiently large fixed $K$, put $l_w=\lceil K\log w\rceil$.
For all sufficiently large $w,R$ and all integers
$l_w\le w_1,w_2\le 2w$,
\[
 0\le \mathcal R_{w_1,w_2}(t)-1\le e^{-ct}
 \qquad (t\ge l_w).
\]
\end{lemma}

\begin{proof}
Let $A,B$ be the entire rows at the times $0,l_w$ and $\Gamma$
the row in between at the lattice time $\lfloor Rl_w/2\rfloor$.
We partition each of $A,\Gamma$ into $O(w^2)$ patches. The comparison
cubes fit for $d=l_w/8$, even at the smallest period.
We fix $\nu=m/2$. If $K$ is large, then the right side of
\eqref{eq:cylseparate} is at most $C w^4 e^{-\nu l_w/8}
\le Ce^{-\nu l_w/16}$ for all large $w$. The ratio in \eqref{eq:cylseparate} is
\[
 \frac{\Pp(\bm\sigma_0=s,\bm\sigma_{Rl_w}=s')}{\pi(s)\pi(s')}
 =\frac{P^{Rl_w}(s,s')}{\pi(s')}
       \le 1+C e^{-\nu l_w/16}
\]
for all rows $s,s'$. We put $s'=s$, multiply by $\pi(s)$ and sum over $s$. Since $P$ is similar to
$T/\lambda=e^{-H/R}$, the sum of the diagonal entries of $P^{Rl_w}$ is the trace, and
\[
 \mathcal R_{w_1,w_2}(l_w)=\sum_sP^{Rl_w}(s,s)\le 1+C e^{-\nu l_w/16}.
\]
For $t\ge l_w$, the sum of $e^{-tE}$ over the
positive eigenvalues $E$ is at most the same sum at $l_w$,
raised to the power $t/l_w$. We absorb the constant at $l_w$, and this
proves the claim.
\end{proof}

The next lemma gives the sharp gap on the torus. It is the reason why, at a total
energy of at most $y<2m$, at most one of four independent tori can be excited.

\begin{lemma}\label{lem:cylgap}
For every $0<\gamma<m$, all positive eigenvalues of $H_{R,w}$
are at least $\gamma$ when $R,w$ are sufficiently large.
\end{lemma}

\begin{proof}
Let $g$ be the first positive eigenvalue. We compare the correlation of an
eigenfunction over a long time with the decay in the bulk. We look for an increasing
eigenfunction, because the bound \eqref{eq:pins} holds only for increasing functions.

There is a nonzero
real increasing eigenfunction $\psi$ of $P$ with eigenvalue
$e^{-g/R}$. To find it, we note that $P$ preserves increasing functions, since the law of the
next row increases with the present one. The indicators of principal upper sets, that is, of the sets
$\{s'\ge s\}$, span all functions of a row, by triangularity in any linear extension of the order. After
we subtract its mean, some such indicator $f$ therefore has a nonzero projection
onto the desired eigenspace in $L^2(\pi)$. As $j\to\infty$,
the functions $e^{jg/R}P^j f$ tend pointwise to that projection, because $P$
is reversible with positive spectrum. All of them are increasing, and so is the limit $\psi$.

We set $l=\lfloor w/4\rfloor$ and consider $G=\operatorname{sgn}\psi(\bm\sigma_0)$
and $F=\psi(\bm\sigma_{Rl})$. The mean of $\psi$ is zero, and $P^{Rl}\psi=e^{-gl}\psi$. Hence
\[
 \Cov(G,F)=\E\big[\operatorname{sgn}\psi(\bm\sigma_0)\,(P^{Rl}\psi)(\bm\sigma_0)\big]
 =e^{-gl}\E_\pi|\psi|.
\]
We take the sign for $G$ because it is bounded, and because the factor $\E_\pi|\psi|$ will cancel at the end.
We reveal the row at time zero in $O(w^2)$ patches. The function $G$ is known after the last
patch, so the covariance is the sum of the expected products of the increments of the two
conditional means. The increments for $G$ are bounded by two. For $F$, the mean absolute
increment at a patch $U$ is bounded by its unconditional
range $\E[F\mid U=+]-\E[F\mid U=-]$, by \eqref{eq:pins}. No other
spins of the two rows were pinned before the revelation.

For the sharp rate, let $\gamma<\nu<m$. The cube of radius
$(l-1)R$ about the patch center embeds and does not meet the far row.
We condition on its boundary and use Theorem~\ref{thm:exterior}. Given any far row,
the probability of $U=\pm$, divided by its
unconditional probability, therefore differs from one by at most
$C_\nu e^{-\nu(l-1)}$. By Bayes' formula,
\[
 \E[F\mid U=\pm]=\sum_{s'}\psi(s')\,\pi(s')\,
 \frac{\Pp(U=\pm\mid\bm\sigma_{Rl}=s')}{\Pp(U=\pm)},
\]
and the range is at most $C_\nu e^{-\nu(l-1)}\E_\pi|\psi|$. We sum over the patches,
cancel $\E_\pi|\psi|>0$ and obtain
\[
 e^{-gl}\le C_\nu w^2 e^{-\nu(l-1)} .
\]
We take logarithms and divide by $l=\lfloor w/4\rfloor$. Since $\nu>\gamma$, the result follows for large $w$.
\end{proof}

\subsection{Doubling the two spatial periods}\label{sec:doubling}

We compute the same partition function in two ways, with two different directions as time. If time runs along a side of
length at least $w$, then only the vacuum survives, up to an exponentially small error, by Lemma~\ref{lem:cyltrace}. This lets us
compare the traces on the wide and on the narrow torus at much shorter times.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>={Stealth[length=2.6mm]},line join=round]
\newcommand{\bbox}[4]{%
  \begin{scope}[shift={(#1,#2)}]
    \filldraw[fill=#4,draw=inkD,line width=0.7pt] (0,0) rectangle (#3,0.8);
    \filldraw[fill=#4!60,draw=inkD,line width=0.7pt] (0,0.8) -- (0.75,1.35) -- (#3+0.75,1.35) -- (#3,0.8) -- cycle;
    \filldraw[fill=#4!90!black,draw=inkD,line width=0.7pt] (#3,0) -- (#3+0.75,0.55) -- (#3+0.75,1.35) -- (#3,0.8) -- cycle;
  \end{scope}}
\begin{scope}[shift={(0,3.35)}]
  \node[right,font=\small\bfseries,inner sep=0pt] at (-0.7,1.95) {Time along the short side};
  \node[left,accB,inner sep=0pt] at (14.35,1.95) {log of the quotient $\;=\;D_{w_2}(t)+\kappa t$};
  \bbox{0}{0}{4.8}{accBfill}
  \bbox{7.0}{0}{2.4}{accBfill}
  \bbox{11.2}{0}{2.4}{accBfill}
  \foreach \xx in {-0.35,6.65,10.85}{\draw[accB,line width=1.6pt,->] (\xx,-0.02) -- (\xx,0.88) node[midway,left,inner sep=3pt] {$t$};}
  \node[below,inner sep=4pt] at (2.4,0) {$2w$};
  \node[below,inner sep=4pt] at (8.2,0) {$w$};
  \node[below,inner sep=4pt] at (12.4,0) {$w$};
  \foreach \xx in {4.8,9.4,13.6}{\node[below right,inner sep=1.5pt] at (\xx+0.38,0.27) {$w_2$};}
\end{scope}
\begin{scope}
  \node[right,font=\small\bfseries,inner sep=0pt] at (-0.7,1.95) {Time along the long side};
  \node[left,accA!75!black,inner sep=0pt] at (14.35,1.95) {log of the quotient $\;=\;B_{w_2}(t)\;=\;O(e^{-cw})$};
  \bbox{0}{0}{4.8}{accAfill}
  \bbox{7.0}{0}{2.4}{accAfill}
  \bbox{11.2}{0}{2.4}{accAfill}
  \draw[accA,line width=1.6pt,->] (0,-0.28) -- (4.8,-0.28) node[midway,below,inner sep=4pt] {$2w$};
  \draw[accA,line width=1.6pt,->] (7.0,-0.28) -- (9.4,-0.28) node[midway,below,inner sep=4pt] {$w$};
  \draw[accA,line width=1.6pt,->] (11.2,-0.28) -- (13.6,-0.28) node[midway,below,inner sep=4pt] {$w$};
\end{scope}
\end{tikzpicture}
\caption{The doubling step. Both rows show the same three periodic boxes. We divide the partition function of the long box by the product
of those of the two short ones, and we compute the logarithm of this quotient twice. If time runs along $t$ (above), then it is $D_{w_2}(t)$, which compares
the traces that we want, plus a term $\kappa t$ from the Perron roots. If time runs along the long side (below), then it lasts at least $w$. Up to an
error $e^{-cw}$ only the vacuum survives, and the Perron roots cancel. So $D_{w_2}(t)+\kappa t$ is exponentially small in $w$, even for $t$ as short as $l_w$. At $t=w$
the traces themselves are close to one, and this shows that $\kappa$ is small as well.}
\label{fig:doubling}
\end{figure}

For $w_2=w$ or $2w$ and integer $l_w\le t\le w$, we set
\[
 D_{w_2}(t)=\log\mathcal R_{2w,w_2}(t)-2\log\mathcal R_{w,w_2}(t),\qquad
 B_{w_2}(t)=\log\mathcal R_{w_2,t}(2w)-2\log\mathcal R_{w_2,t}(w).
\]
In $D_{w_2}(t)$ the time is $t$, and in $B_{w_2}(t)$ the time runs along the side that we
double (Figure~\ref{fig:doubling}). Both come from the same quotient of partition functions. If the
first coordinate is time, then the Perron roots in \eqref{eq:cylZ} cancel. If
the last coordinate is time, then they leave a term that is
linear in $t$. So there is a number $\kappa$, independent of $t$, with
\[
 \log\frac{\mathcal Z(2w,w_2,t)}{\mathcal Z(w,w_2,t)^2}
 =B_{w_2}(t)=D_{w_2}(t)+\kappa t .
\]
At $t=w$ this gives $\kappa=(B_{w_2}(w)-D_{w_2}(w))/w$, and therefore
\[
 D_{w_2}(t)=B_{w_2}(t)+\frac{t}{w}\big(D_{w_2}(w)-B_{w_2}(w)\big).
\]
Every trace on the right is taken at a time of at least $w$, with
both spatial periods in $[l_w,2w]$. By Lemma~\ref{lem:cyltrace},
$|D_{w_2}(t)|$ is therefore at most $Ce^{-cw}$.

We double one period after the other. Since $\mathcal R_{w,2w}=\mathcal R_{2w,w}$, we have
\[
D_{2w}(t)+2D_w(t)=\log\mathcal R_{2w,2w}(t)-4\log\mathcal R_{w,w}(t).
\]
The traces themselves are bounded by two, so
\begin{equation}\label{eq:cylquad}
 \left|\mathcal R_{2w,2w}(t)-\mathcal R_{w,w}(t)^4\right|
       \le C e^{-cw}\qquad (l_w\le t\le w,\ t\in\N).
\end{equation}
The torus of side $2w$ thus has almost the same traces as four independent tori of side
$w$. The error is exponentially small in $w$, even at times of order $\log w$, so we can
combine many traces.

\begin{proof}[Proof of Theorem~\ref{thm:count}]
We want to count the energies below $z$, but we know the traces only at integer
times. We therefore approximate the indicator function of $\{E\le z\}$ by a polynomial in
$e^{-E}$. This is the filter of \cite[Lemma~6.2]{Othree} and \cite[Appendix~B]{JK}. We
give the proof for our shorter time $l_w$.

\emph{The filter.} Suppose that we toss $k$ coins with success probability $e^{-E}$. For
large $k$, the probability of at least $j_0$ successes drops from almost one to almost zero when
$E$ passes the value with $ke^{-E}=j_0$, and it is a polynomial in $e^{-E}$. We choose $y<y_1<2\gamma<2m$ with $\gamma>0$, and we set
$k=\lfloor\sqrt w\rfloor$ and $b=b(w)=k^{-1/8}$. For $z\in[y,y_1]$ we put
\[
 j_0=\lceil k e^{-(z+b/2)}\rceil,\qquad
 Q(x)=\sum_{j=j_0}^k \binom kj x^j(1-x)^{k-j}.
\]
For $w$ large the monomials of $Q$ have degrees in $[l_w,k]$,
and the sum of the absolute values of its coefficients is at most
$\sum_j\binom kj 2^{k-j}=3^k$. For $E\ge0$ the value
$Q(e^{-E})$ is the probability above, so it lies in $[0,1]$. The threshold $j_0/k$ lies between $e^{-z}$ and
$e^{-(z+b)}$. Uniformly in $z$, with $\epsilon_w=C e^{-ck^{3/4}}$,
\[
 Q(e^{-E})\ge1-\epsilon_w\quad(E\le z),\qquad
 Q(e^{-E})\le\epsilon_w e^{-l_w E}\quad(E\ge z+b).
\]
These are tail bounds for the binomial law, and we prove them in Appendix~\ref{app:filter}. The extra factor $e^{-l_wE}$
in the second bound lets us sum over all large energies.

\emph{One doubling.} We apply \eqref{eq:cylquad} to each monomial of $Q$. The sum of
$Q(e^{-E})$ over the energies at width $2w$ therefore
differs by at most $C3^k e^{-cw}$ from the sum of $Q(e^{-(E_1+E_2+E_3+E_4)})$ over ordered
quadruples of energies at width $w$. If $w$ is so large that $y_1+b<2\gamma$, then by Lemma~\ref{lem:cylgap} a quadruple
of total energy below $z+b$ has at most one entry that is not the vacuum. With $N=N_{R,w}(z+b)$, the number of such quadruples is at most
\[
 1+4(N-1)\le4N .
\]
For all other quadruples we use the second bound on $Q$. Consequently
\[
 (1-\epsilon_w)N_{R,2w}(z)
 \le 4 N_{R,w}(z+b)+\epsilon_w\mathcal R_{w,w}(l_w)^4
      +C3^k e^{-cw}.
\]
The trace is bounded by Lemma~\ref{lem:cyltrace}, and $3^k$ with $k\le\sqrt w$ is much smaller than $e^{cw}$. The
vacuum is counted, so $N_{R,w}(z+b)\ge1$, and we can absorb the additive errors into the factor. This yields
\[
 N_{R,2w}(z)\le 4(1+C\epsilon_w)N_{R,w}(z+b).
\]

\emph{Iteration.} On dyadic widths both $b(w)$ and $\epsilon_w$ are summable.
We choose a sufficiently large dyadic $w_0$, so that the sum of the
shifts $b(w)$ from $w_0$ onward is less than $y_1-y$. Then we iterate down
from the width $2^j w_0$ with the threshold $y$. At each step we increase the threshold
by the shift for the smaller width, so it stays below $y_1$. The product of
the factors $1+C\epsilon_w$ is bounded, and at the last width
\[
N_{R,w_0}(y_1)\le e^{l_{w_0}y_1}\mathcal R_{w_0,w_0}(l_{w_0})
\]
is bounded uniformly in large $R$. Hence for $w=2^jw_0$
\[
 N_{R,w}(y)\le C\,4^j=C\left(\frac{w}{w_0}\right)^2 .
\]
This is the claimed growth with the area.
\end{proof}

\section{From the state count to the full particle spectrum}
\label{sec:spectral}

We now pass from the torus to the limiting quantum theory. First we identify its Hilbert
space. Then we use spatial translations of a finite collection of vectors to test the count of
Theorem~\ref{thm:count}. If there were $n$ independent states at each momentum, then the torus would have at least $c\,nw^2$ independent
states of low energy, with a constant $c>0$ that does not depend on $n$. But it has room for only $C_yw^2$. The argument allows vectors that depend on the momentum in a merely
measurable way. In particular, it controls multiplicities as well as states
orthogonal to every linear smear of the spins. From here on, $\lambda$ denotes a mass.

\subsection{Reconstruction of the physical Hilbert space}\label{sec:reconstruction}

We reconstruct the quantum theory from the field $X$ and show that its Hilbert space is
the whole space $\cH$ of Section~\ref{sec:gap}. This is needed because the state count will use
vectors made from all local observables, without any order in time, whereas the
reconstruction starts from tests that are ordered in time.

Let $\mathfrak S_j$ be the $j$-th moment of $X$, as a distribution in $j$ points. For $q\ge 2$,
Theorem~\ref{thm:bulk} gives
\begin{equation}\label{eq:osproxy}
 \|X(f)\|_{L^q}\le C\|f\|_1+
 C\sqrt q\,\left(\int_{\R^3\times\R^3}
       \frac{|f(x)f(y)|}{|x-y|^{2\Delta}}\,dx\,dy\right)^{1/2}.
\end{equation}
This applies separately to real and imaginary parts. The
kernel is locally integrable, since $2\Delta<3$. We split it at distance one and bound the right side by
$C\sqrt q\,(\|f\|_1+\|f\|_\infty)$. By H\"older's inequality there are a single
Schwartz seminorm $\|\cdot\|_{\mathcal S}$ and a constant $C$, both independent of $j$, with
\[
 |\mathfrak S_j(f_1\otimes\cdots\otimes f_j)|
 \le (C\sqrt{j+1})^j\prod_{i=1}^j \|f_i\|_{\mathcal S}.
\]
The Schwartz kernel theorem shows that the moments are tempered distributions. The prefactor
is at most $C_1^j(j!)^{1/2}$, so this is the product form of the linear
growth hypothesis in \cite{OSII}.

\begin{remark}[Direct bound on joint Schwartz tests]\label{rem:joint}
For a joint test function of $j$ points there is a direct bound with the same growth in
$j$, in which the test carries a polynomial weight of degree linear in $j$. It is not
needed for the proofs, and we state and prove it in Appendix~\ref{app:reconstruction}.
\end{remark}

The moments are invariant under Euclidean motions and permutations. They are reflection
positive, because we can approximate polynomials in the smears by bounded Lipschitz truncations in
ordinary $L^2$. And they cluster, by the gap of Theorem~\ref{thm:bulk}: a connected
expectation of two groups of smears far apart is a matrix element of $e^{-tH}$ on
$\Omega^\perp$ for a large time $t$ (Appendix~\ref{app:reconstruction}).

We can therefore apply the Osterwalder--Schrader reconstruction theorem in Euclidean
dimension three \cite[Sec.~IV.1, (4.2) and Theorem
$E''\to R'$, p.~287]{OSII}. We use the scalar version, with two
spatial variables in the spatial Schwartz spaces and the corresponding
Lorentz group, as in the dimension-independent formulation
\cite[Theorem VII.1 and Corollary VII.2]{Jaffe}. This gives a local tempered scalar
Wightman field $\phi$. The continuation uses the corrected growth theorem
of \cite{OSII}.

The Hilbert space in this construction is the
completion of tests with strictly ordered positive Euclidean times,
with the scalar product obtained by reflection. Spatial translations and
the positive-time semigroup are the induced translations of those
tests \cite[Secs.~4.1, 4.3]{OSI}.

We now show that this space agrees with $\cH$. Compact tests supported in the open ordered region
are limits of sums of tensors on disjoint ordered time intervals, by
a partition into product boxes and smooth tensor approximation.
These tests suffice for the ordered completion by cutoff and
approximation in the Schwartz topology (tests supported in the closed
region are flat at its boundary). Their reflected scalar products
are those of the corresponding polynomials in $\cH$.

Conversely, polynomials in the smears are dense in $\cH$, and up to a small error each of them can be ordered in
time. The reason is that the terms in which two factors come close in time add up to a small
error when we cut the time axis into thin slabs (Appendix~\ref{app:reconstruction}). Thus the
reconstructed space is exactly $\cH$, with its $\Omega$ and $H$. The same estimate shows that $\phi$ is not a Gaussian field.

\subsection{Spatial sampling}\label{sec:sampling}

We write $U(t,x)=\exp(i tH-i x\cdot P)$, $x\in\R^2$, for the real
space-time translations and $M=(H^2-|P|^2)^{1/2}$ for the mass operator. The joint
spectrum of $(H,P)$ lies in the closed forward cone. By Lorentz invariance and
the gap, every point of the spectrum other than the vacuum has mass at least $m$.
Indeed, a timelike point can be brought to rest, and a nonzero null
point could be boosted to arbitrarily small energy. Moreover
$\inf\spec(M|_{\Omega^\perp})=m$, since $M\le H$.

The next lemma produces many orthogonal states of low energy, unless there are only finitely many shells
of finite multiplicity.

\begin{lemma}\label{lem:flatpackets}
Fix $m\le b<y_0<2m$ and $a>0$ with
$b^2+2a^2<y_0^2$. Unless the part of the representation with
$m\le M\le b$ consists of finitely many shells of finite
multiplicity, for every $n$ there are unit vectors
$v_1,\ldots,v_n$ of energy at most $y_0$ such that
\[
 \{U(0,x)v_j: x\in(\pi/a)\Z^2,\ 1\le j\le n\}
 \quad\text{is orthonormal}.
\]
\end{lemma}

\begin{proof}
The multiplicity of a shell is the dimension of the space of states at a fixed momentum, that is, in a momentum fiber.
The space is separable by the test-function construction. We use the
joint spectral theorem for the commuting translations \cite[Theorem~2.C.2(1)]{BdH} on this mass interval, with coordinates
$(\lambda,p)$ and energy $\omega_\lambda(p)=
\sqrt{\lambda^2+|p|^2}$.

The mass and the momentum of these states are independent in the following sense. There are a measure $\rho$ on the masses and
a Hilbert space $\mathcal K$ such that this part of the representation is
\[
 L^2(\R^2,d^2p;\mathcal K),\qquad
 \mathcal K=\int^\oplus \C^{k(\lambda)}\,d\rho(\lambda),
\]
where $k(\lambda)$ is the multiplicity (with $\ell^2$ in place of $\C^{k(\lambda)}$ if it is infinite), and a spatial translation by $x$ multiplies by $e^{-ix\cdot p}$. This follows from
Lorentz invariance by a standard argument (Appendix~\ref{app:reconstruction}).

If $\mathcal K$ has finite
dimension, then $\rho$ consists of finitely many atoms of finite
multiplicity. Otherwise we take
$n$ orthonormal vectors $e_1,\ldots,e_n$ in $\mathcal K$ and put
\[
 v_j(p)=\frac{1}{2a}\,\one_{[-a,a]^2}(p)\,e_j .
\]
On the square $[-a,a]^2$ the exponentials $e^{-ix\cdot p}$ with $x\in(\pi/a)\Z^2$ are orthogonal, and this
proves that the translates are orthonormal. The energy of $v_j$ is at most $(b^2+2a^2)^{1/2}<y_0$.
\end{proof}

\begin{proposition}\label{prop:allshells}
For every $b<2m$ the nonvacuum spectrum up to mass $b$ consists of
finitely many isolated mass shells of finite multiplicity. In
particular there is a shell at $m$.
\end{proposition}

\begin{proof}
We suppose that Lemma~\ref{lem:flatpackets} gives the indicated vectors for
all $n$, and we derive an upper bound for $n$. For this we compare the trace of $e^{-tH}$ on $N$ translated
vectors with the number of states of the torus below an energy $y$. Each vector has
energy at most $y_0<y$ and contributes at least $e^{-ty_0}$ to this trace. The torus states
above $y$ account for at most $e^{-ty}$ per vector. So the torus must have at least $cN$ states
below $y$, with $c>0$ independent of $n$. But $N$ is of order $nw^2$, and
Theorem~\ref{thm:count} allows only $C_yw^2$ states.

We fix $y_0<y<2m$ and $t>0$ and write
\[
 \theta_0=e^{-ty_0}>\theta_1=e^{-ty}.
\]
Let $\varepsilon>0$ be small compared with $\theta_0-\theta_1$, independently of $n$.

\emph{Many vectors.} We approximate each $v_j$ to within $\varepsilon$ in $\cH$ by a
bounded Lipschitz local observable $F_j$ whose smears are compactly supported at positive times.
We translate both lists by the points of the sampling lattice $(\pi/a)\Z^2$ in $[-w/8,w/8]^2$,
where $w$ runs through the widths in Theorem~\ref{thm:count}. A side of length $w/4$ contains
$aw/(4\pi)+O(1)$ points at the spacing $\pi/a$. So each list has
\[
 N=n\left(\frac{aw}{4\pi}+O(1)\right)^2
\]
vectors. Let $\mathsf V$ and $\widetilde{\mathsf V}$ be the maps from $\C^N$ to $\cH$ whose columns are
the ideal vectors and the approximations. Then $\mathsf V^*\mathsf V=I$ and
$\|\widetilde{\mathsf V}-\mathsf V\|_{\rm HS}\le\varepsilon\sqrt N$. For every contraction $K$, we have
\[
 \widetilde{\mathsf V}^*K\widetilde{\mathsf V}-\mathsf V^*K\mathsf V=(\widetilde{\mathsf V}-\mathsf V)^*K\widetilde{\mathsf V}+\mathsf V^*K(\widetilde{\mathsf V}-\mathsf V).
\]
We bound each product in trace norm by two Hilbert--Schmidt norms and obtain
\begin{equation}\label{eq:traceerror}
 \|\widetilde{\mathsf V}^*K\widetilde{\mathsf V}-\mathsf V^*K\mathsf V\|_1
 \le (2+\varepsilon)\varepsilon N=:\eta N .
\end{equation}
So the error per column need not shrink as $w$ increases.

\emph{The same vectors on the torus.} For fixed $w$ we put the approximating observables on the periodic
lattice and use $X_R$ in the lifted box. An observable $F$ at positive times
gives the row vector with entries
\[
 \Omega_{R,w}(s)\,\E_{R,w}[F\mid \bm\sigma_0=s]
\]
in the stationary cylinder law. By reversibility and the Markov property of the rows,
the inner product of this vector with the $k$-step transfer of another one
is the expectation of the reflected conjugate of the first observable
times the second one shifted by $k$ steps. Let $\widetilde{\mathsf V}_R$ be the resulting
column map and set
\[
 G_R(0)=\widetilde{\mathsf V}_R^*\widetilde{\mathsf V}_R,\qquad
 G_R(t)=\widetilde{\mathsf V}_R^*e^{-\lfloor Rt\rfloor H_{R,w}/R}\widetilde{\mathsf V}_R .
\]

For each fixed list and sufficiently large $w$, all pairs, including
reflections and shifts, fit inside boxes of extent $2w/3$ in each
coordinate. We apply Lemma~\ref{lem:compare} and the convergence in the bulk. For every
entry of the two matrices
\[
G_R(0)-\widetilde{\mathsf V}^*\widetilde{\mathsf V}\qquad\text{and}\qquad G_R(t)-\widetilde{\mathsf V}^*e^{-tH}\widetilde{\mathsf V},
\]
the upper limit of its absolute value as $R\to\infty$ is at most $C_n e^{-c w}$. The constant
depends only on the fixed observables. Rounding a time shift changes a
bulk smear by a term that tends to zero in $L^2$, since the second moments
converge on Schwartz tests and are equicontinuous. The trace norm is at most the sum of the absolute values of the entries. So the limiting
errors in trace norm are at most $C_n N^2e^{-c w}=o(N)$ as $w\to\infty$
with $n$ fixed.

\emph{Low energy states on the torus.} Let $\Pi_R=\one_{[0,y]}(H_{R,w})$. Its rank is $N_{R,w}(y)$. With
$\theta_{1,R}=e^{-y\lfloor Rt\rfloor/R}$ we have
\[
 e^{-\lfloor Rt\rfloor H_{R,w}/R}\le\theta_{1,R}I+\Pi_R .
\]
The trace of $\widetilde{\mathsf V}_R^*\Pi_R\widetilde{\mathsf V}_R$ is at most the sum
of the largest $\min(N,\operatorname{rank}\Pi_R)$ eigenvalues of
$G_R(0)$, hence at most $\operatorname{rank}\Pi_R+\|G_R(0)-I\|_1$.
It follows that
\[
 \operatorname{rank}\Pi_R
 \ge \Tr G_R(t)-\theta_{1,R}\Tr G_R(0)-\|G_R(0)-I\|_1 .
\]
Since the ideal vectors have energy at most $y_0$, we have $\mathsf V^*e^{-tH}\mathsf V\ge\theta_0 I$. By \eqref{eq:traceerror} and the
comparison of the entries, the three terms on the right are, up to $o(N)$, at least $(\theta_0-\eta)N$, at least $-\theta_1(1+\eta)N$ and at least
$-\eta N$. With Theorem~\ref{thm:count} we obtain
\[
 C_y w^2\ \ge\ \liminf_{R\to\infty}\operatorname{rank}\Pi_R
 \ \ge\ N\big(\theta_0-\theta_1-(2+\theta_1)\eta-o(1)\big).
\]

We have chosen $\varepsilon$ so small that the bracket is at least $(\theta_0-\theta_1)/2$ for large $w$.
When we divide by $w^2$ and let $w$ tend to infinity, we obtain
\[
 n\left(\frac{a}{4\pi}\right)^2\frac{\theta_0-\theta_1}{2}\le C_y .
\]
No constant here depends on $n$, so $n$ cannot be arbitrarily large, a contradiction. Hence there are only finitely many shells up to mass $b$, each of finite multiplicity. We apply this conclusion
on slightly larger compact intervals and see that the shells are isolated, also at
the lower edge $m$.
\end{proof}

\subsection{Spin residue and large distances}\label{sec:residue}

Let $C_X$ denote the connected two-point distribution in the
difference variable. We show that there is a positive measure $\sigma$ on masses with
\begin{equation}\label{eq:spinresidue}
 C_X(z)=\int_{[m,\infty)}\frac{e^{-\lambda |z|}}{4\pi |z|}
                 \,d\sigma(\lambda)\qquad (z\ne0).
\end{equation}
This is the K\"all\'en--Lehmann representation, and we include a short derivation.

By positivity and the spectral theorem, the centered scalar Wightman two-point function has a
positive tempered momentum measure, and its support lies on the nonvacuum spectrum. By Lorentz invariance, its disintegration in the mass
has conditional measures proportional to the invariant measure on the hyperboloid,
\[
\frac{d^2p}{(2\pi)^2\,2\omega_\lambda(p)} .
\]
We absorb the constants in $\sigma$. The measure $\sigma$ has at most polynomial growth, see Appendix~\ref{app:reconstruction}.

At Euclidean time $r>0$ and zero spatial displacement we use polar coordinates and
substitute $\omega=\omega_\lambda(p)$, so that $|p|\,d|p|=\omega\,d\omega$. This gives
\[
 \int_{\R^2}\frac{e^{-r\omega_\lambda(p)}}{(2\pi)^2\,2\omega_\lambda(p)}\,d^2p
 =\frac1{4\pi}\int_\lambda^\infty e^{-r\omega}\,d\omega=\frac{e^{-r\lambda}}{4\pi r}.
\]
The continuation at ordered times and Euclidean invariance now give \eqref{eq:spinresidue}.

We now show that $\sigma$ has an atom at $m$. If it had none, then by Proposition~\ref{prop:allshells}
there would be an interval above $m$ without spin spectrum.
The ordered Euclidean representation would then bound each
centered linear reflected time correlation by a constant times
$e^{-(m+\epsilon)t}$, with some common $\epsilon>0$, since the
two smears stay away from the reflection plane.
This contradicts the last statement of Theorem~\ref{thm:bulk}, by which the linear smears reach the gap.
Hence $Z=\sigma(\{m\})>0$. Since $\sigma$ grows at most polynomially and its next mass is strictly larger than $m$, we have for some $\epsilon>0$
\[
 C_X(z)=\frac{Z}{4\pi |z|}e^{-m|z|}
           +O\big(|z|^{-1}e^{-(m+\epsilon)|z|}\big)
 \qquad (|z|\to\infty).
\]

\subsection{Scattering below the first continuum threshold}
\label{sec:scattering}

Let $\mathcal K_1=\one_{[m,2m)}(M)\cH$ be the space of the one-particle states below $2m$. We construct states of several
particles by the method of Haag \cite{Haag} and Ruelle \cite{Ruelle}. On the domain of the Wightman polynomials,
this needs no assumption about bounded local generators, and we do not assume that
the spin field alone creates every particle.

\begin{proposition}\label{prop:scattering}
There are incoming and outgoing isometries from the symmetric Fock
space over $\mathcal K_1$ into $\cH$, equal to the natural maps on
the vacuum and one-particle space and intertwining the Poincar\'e
actions. In particular the two-particle continuum starts at $2m$.
\end{proposition}

\begin{proof}
We first build operators that create one particle from the vacuum, and we state two estimates for their products. Then we take the
limits of these products in the distant past and future and compute their scalar products. At the end we treat Lorentz covariance and the
continuum.

We use the vectors that Wightman polynomials with joint Schwartz tests create from the vacuum. The jointly smeared
operators and their adjoints act on this domain, see Appendix~\ref{app:haagruelle}.

\emph{Operators that create one particle.} First we keep only a finite set of shells below $2m$. We choose one
open mass interval that contains these masses, with positive lower
endpoint and with length strictly less than $m$. Let $B$ be a polynomial
in fields smeared with smooth compactly supported space-time tests,
and write $B(x)=U(x)BU(x)^*$. We use the convention
$\widehat f(k)=\int f(x)e^{ik\cdot x}\,d^3x$ with the Minkowski
pairing $k\cdot x=k^0x^0-\mathbf k\cdot\mathbf x$.

We choose $\widehat f$ smooth, with compact support inside the future
timelike region of that mass interval, so that it meets the spectrum only on
one chosen shell of mass $\lambda$. Then we define
\[
 B_t=\int f_t(x)B(x)\,d^3x,\qquad
 \widehat f_t(k)=\widehat f(k)e^{it h_\lambda(k)},\qquad
 h_\lambda(k)=k^0-\omega_\lambda(\mathbf k).
\]
All finite products on the vacuum are defined by joint Schwartz
smearing. Since $h_\lambda$ vanishes on the shell, the vector
\[
 B_t\Omega=\widehat f(H,P)B\Omega
\]
does not depend on $t$. Moreover $B_t^*\Omega=0$, since $B_t^*$ lowers the energy. The vectors $B_t\Omega$ span a dense
subspace on the chosen shell, because local polynomial vectors are
dense by cyclicity and we can exhaust the isolated part of the spectrum by compact momentum
cutoffs. The \emph{velocity window} of a packet is the compact set of its velocities, the image of $\supp\widehat f$ under
$\mathbf k/\omega_\lambda(\mathbf k)$. With smooth cutoffs we can place it inside any given open set of velocities.

\emph{Two estimates for products.} For timelike
supports as above,
\begin{equation}\label{eq:exactpair}
 B_{i,t}^* B_{j,t}\Omega
    =\langle B_{i,t}\Omega,B_{j,t}\Omega\rangle\Omega .
\end{equation}
The reason is that the spectral support of the left side is contained in
$\supp\widehat f_j-\supp\widehat f_i$, which we check for our unbounded
polynomials in Appendix~\ref{app:haagruelle}. For two future timelike momenta $k,l$ the reverse Cauchy inequality $k\cdot l\ge\sqrt{k^2}\sqrt{l^2}$
gives
\[
 (k-l)^2\le(\sqrt{k^2}-\sqrt{l^2})^2<m^2 ,
\]
since both masses lie in an interval shorter than $m$. The spectrum contains no such point except the vacuum, and
\eqref{eq:exactpair} follows.

The second estimate says that particles with different velocities separate. Operators with disjoint velocity windows commute
up to $O(|t|^{-N})$ for every $N$, in any fixed finite product on
the vacuum, also with adjoints or time derivatives. The reason is visible in the Fourier inversion formula for $f_t$, whose phase is
\[
 t\big(k^0-\omega_\lambda(\mathbf k)\big)-k^0x^0+\mathbf k\cdot\mathbf x .
\]
Its gradient in $(k^0,\mathbf k)$ is $\big(t-x^0,\ \mathbf x-t\mathbf k/\omega_\lambda(\mathbf k)\big)$. So $f_t$ is concentrated near the points with
\[
 x/t=(1,\mathbf k/\omega_\lambda(\mathbf k)),
       \qquad k\in\supp\widehat f .
\]
For disjoint velocity windows these regions are spacelike separated for large
$|t|$, and local operators commute there. We prove the norm estimate in Appendix~\ref{app:haagruelle}.

\emph{Limits and scalar products.} For pairwise disjoint velocity windows we differentiate
$B_{1,t}\cdots B_{r,t}\Omega$ in $t$. We commute each derivative to the
right, where it annihilates the vacuum. By the second estimate the error is integrable, so the norm limits exist as
$t\to\infty$ and as $t\to-\infty$.

The scalar product of two such limits is the bosonic
pairing, that is, the sum over all bijections of the products of one-particle
inner products. To see this, we commute each adjoint to the right. It either meets a packet
with nearly the same velocities, and the pair contracts by \eqref{eq:exactpair}, or it reaches
the vacuum and annihilates it (Appendix~\ref{app:haagruelle}). The limit of $B_{1,t}\cdots B_{r,t}\Omega$ therefore corresponds to $\sqrt{r!}$ times the orthogonal
symmetrization of the tensor of the $r$ one-particle vectors.

Products with pairwise disjoint velocity windows are dense in the symmetric Fock space, because coincident velocities form a null set. By the pairing above, the limits
therefore extend to isometries. If we exhaust the shells by increasing finite sets, we reach all of $\mathcal K_1$, and the isometries intertwine the translations. The details are in
Appendix~\ref{app:haagruelle}.

\emph{Lorentz covariance and the continuum.} Let $\Lambda$ be a proper orthochronous Lorentz transformation. It turns a packet with the
phase $h_\lambda(k)$ into a packet of another local polynomial with the phase $h_\lambda(\Lambda^{-1}k)$. Both phases
vanish on the shell, so with either phase the new polynomial creates the same vector from the vacuum. We interpolate linearly between the two phases. In
Appendix~\ref{app:haagruelle} we show that packets with different velocities stay spacelike separated along
the whole interpolation. The derivative in the interpolation parameter
annihilates the vacuum, so as in the limits above it does not change the result. Hence the isometries intertwine the Poincar\'e actions.

It remains to look at two particles of the mass $m$ found in Proposition~\ref{prop:allshells}. The total momentum of the pair is
the sum of the two momenta, and its invariant masses
fill $[2m,\infty)$, as we see already at opposite spatial momenta.
The sum map has rank three away from equal velocities. The product
spectral measure therefore pushes forward to an absolutely
continuous measure there, and its support reaches the threshold.
Symmetrization preserves this support, since we can use pairs of disjoint
momentum sets and their swaps. With
Proposition~\ref{prop:allshells} this proves the statement about the continuum.
\end{proof}

\section{Discussion}\label{sec:discussion}

Near a solvable point one can find particles by an expansion. Here no such
point is available, and counting takes its place. The argument has
two halves that need different properties of the model. The comparison in
Section~\ref{sec:exterior} and the state count in
Section~\ref{sec:cylinder} rest on ferromagnetic inequalities and on the
estimates of~\cite{Hot,Mag,Therm,Huang} near the critical point. The
passage from the count to the particles in Section~\ref{sec:spectral} uses
little about the Ising model. It needs a relativistic theory with
a mass gap, a lattice approximation whose observables on a large torus agree with those
in infinite volume up to exponentially small errors, and the bound $C_yw^2$. We therefore expect that it applies to other models in which such a count is
available. The following problems seem natural to us.

\subsection*{The lightest particle}
Theorem~\ref{thm:main} leaves open whether there could be two different
particles of the smallest mass $m$.

\begin{conjecture}[One lightest particle]\label{conj:simple}
In both regimes, and for every value of $u$ allowed there, the shell of
mass $m$ has multiplicity one.
\end{conjecture}

On a finite lattice torus the corresponding statement is true: the first
level above the vacuum is simple. We sketch the reason. Let $P$ be the
transition matrix of the rows from Section~\ref{sec:cylinder}, and
consider functions of a row up to additive constants. The increasing functions
then form a closed convex cone, which contains no line and has nonempty interior. If
$f$ is increasing and not constant, then turning one spin of the present
row from minus to plus strictly raises the mean of $f$ in the next row,
since the spins within a row are coupled ferromagnetically, the torus is
connected and all configurations have positive probability. So $P$ maps all nonzero elements of the cone into its interior.

By the Perron--Frobenius theorem for cones, the largest eigenvalue of $P$
below $1$ is simple, and its eigenfunction is strictly increasing. By uniqueness
this function is invariant under the translations of the torus, so it describes a
particle at rest. What is missing is a lower bound for the distance to the next
state at rest that stays positive when the mesh tends to zero and the torus grows.

\subsection*{A second particle}
At zero field, no further mass is expected below $2m$. The states that are even
under the spin flip have no masses below $2m$ apart from the vacuum
\cite[Proposition~2.1]{Scatter}. For the odd states we conjectured in the same paper
that $m$ is the only mass below $3m$. In a
magnetic field this seems to change. Numerical work on the critical theory
perturbed by its spin field finds a second particle with a mass of about
$1.96\,m$~\cite{FFKX}. This is close to the threshold, so the number alone is weak
evidence, but there is also a reason for such a particle. The field breaks the
spin-flip symmetry, so two particles can exchange a third one, and this should
produce an attraction. In two space dimensions even a weak attraction
binds two slow particles, just below the threshold~\cite{Simon}.

\begin{conjecture}[A second particle in a field]\label{conj:second}
On the magnetic axis there is exactly one mass strictly between $m$ and
$2m$, and its shell has multiplicity one.
\end{conjecture}

By Proposition~\ref{prop:allshells} there are only finitely many masses up
to any $b<2m$, so the conjecture is about a finite list for each such $b$. In the
plane, the corresponding theory has two masses strictly between $m$ and $2m$ in Zamolodchikov's
prediction~\cite{Zam}. If there is no second particle at zero field and one on the magnetic
axis, then it should appear somewhere in between, when the field $u$ grows
in the thermal regime. At zero field the scattering amplitude
in~\cite{Scatter} has the sign of a repulsive force, which the attraction must
first overcome. We therefore expect the second particle to emerge from the
continuum at $2m$ only at some nonzero value of $u$.

\subsection*{From one regime to the other}
A strong field should make the thermal regime look like the magnetic axis, and
the scaling at short distances suggests how. Write $m(u)$ for the gap in the thermal regime, and
$m_c$ for the gap on the magnetic axis at $u=1$. At
short distances, the zero-field thermal limit $X^0$ looks like the critical
field: as $b\downarrow0$, $b^\Delta X^0(b\,\cdot)$ converges to a positive multiple
$a\Phi$ of the critical scaling limit $\Phi$ \cite[Theorem 1.1]{Hot}. Here $\Phi$ is
the limit of $s_R^{-1}\sum_i f(i/R)\sigma_i$ at $\beta=\beta_c$ and $h=0$. If we choose $b=|u|^{-1/(3-\Delta)}$, then in the new
units the field has strength one, while the distance from the critical temperature tends
to zero as $|u|\to\infty$.

\begin{conjecture}[Crossover of the gap]\label{conj:crossover}
\[
 \lim_{|u|\to\infty}\frac{m(u)}{|u|^{1/(3-\Delta)}}=a^{1/(3-\Delta)}\,m_c .
\]
\end{conjecture}

The gap $m(u)$ does not decrease when $|u|$ grows. This follows from the
Griffiths--Hurst--Sherman inequality~\cite{GHS}, by which the spin covariance
decreases in $|u|$, and from Theorem~\ref{thm:main}(c). The hard part of the conjecture is the lower bound for $m(u)$, because it needs
exponential decay that is uniform in large fields.

\subsection*{Masses near the threshold}
By Theorem~\ref{thm:main}, the masses below $2m$ can accumulate only at $2m$.

\begin{openquestion}[Accumulation at the threshold]\label{oq:accumulate}
Can there be infinitely many masses below $2m$?
\end{openquestion}

Our count does not exclude this, since we have no control over $C_y$ in
Theorem~\ref{thm:count} as $y$ increases to $2m$. One would have to
understand the forces between two slow particles.

\subsection*{The ordered phase}
If the temperature increases to its critical value at zero field, our method
cannot start until a mass gap is known for the limit.

\begin{openquestion}[Particles in the ordered phase]\label{oq:ordered}
Do isolated particles exist in the scaling limit from below the critical
temperature at zero field?
\end{openquestion}

Monte Carlo data on the lattice indicate a bound state with a mass of about
$1.8\,m$~\cite{CHPZ}, so the spectrum should be richer than at zero field
above the critical temperature.

\subsection*{Completeness}
Finally, we do not know whether the scattering states of
Proposition~\ref{prop:scattering} span the Hilbert space. This is the question of asymptotic completeness, which Jaffe and Witten~\cite[Sec.~6]{JW} call a fundamental problem. We do not know of an interacting theory in three
space-time dimensions for which it has been solved. In~\cite{Scatter} we
propose to begin with energies just above $2m$.

\appendix
\section{Uniqueness, moments, symmetries and short distances}\label{app:joint}

\emph{Uniqueness of the lattice law.} We compare a
large box with all boundary spins plus and the same box with all boundary spins
minus. The difference of the two means of a given spin is the influence of the
boundary. By \cite[Theorem 1.1]{DSS} it is largest at zero field. There it
equals twice the mean with plus boundary spins, which increases
with $\beta$ and tends to zero at $\beta_c$ as the box grows
\cite[Corollary 1.5 and Proposition B.1]{ADS}. We can couple the two laws in
increasing order, so in the limit they agree on every finite set. The same
argument works for inhomogeneous fields with these couplings.

\emph{Exponential moments.} To prove \eqref{eq:proxy}, we tilt the lattice law by $e^{tX_R(f)}$ with
$0\le t\le1$. The tilt adds the field $tf(i/R)/S$ at the site $i$, so the
covariances are still at most $G_\beta(i-j)$. If $\Var_t$ denotes the variance under the
tilted law, then
\begin{align*}
 \log \E_R e^{X_R(f)-\E_R X_R(f)}
 &=\int_0^1(1-t)\Var_t\big(X_R(f)\big)\,dt\\
 &\le \frac{1}{2S^2}\sum_{i,j}|f(i/R)f(j/R)|G_{\beta_c}(i-j).
\end{align*}
We split the sum at $|i-j|=R$ and see that it is bounded by a constant times the square of a fixed Schwartz
seminorm. With $S$ replaced by $s_R$, it converges to a constant times the
critical pair integral, by the critical field limit. If $f$ changes sign, then
we approximate $|f|$ by smooth functions in a weighted uniform norm, which the
same bound permits. Since $S\asymp s_R$, this proves \eqref{eq:proxy}.

The seminorm in this bound does not depend on $R$, so the tests may vary with $R$ as long as they
converge in Schwartz space. We may therefore round $\xi$ to $R$ in the zero-field theorem of \cite{Hot},
since this only rescales the tests and the prefactor by factors that tend to one. We may
also use $\xi$ instead of $R$ in the applied field, because the test is then dilated by $\xi/R$ and the amplitude changes by the
factor $(\xi/R)^{3/2}$ or its reciprocal. By the tilt argument in Section~\ref{sec:addfield}, the limit is the same.

\emph{Symmetries.} Rotation invariance follows from the radial cutoffs and the
invariance of $X^0$. Translation invariance and reflection positivity
hold on the homogeneous lattice. They pass to the limit when we approximate
translations by lattice translations and use the convergence of bounded continuous
functions of finitely many smears.

\emph{Short distances.} For $f_b(x)=b^{-3}f(x/b)$, we compare
$b^\Delta X_R(f_b)$ in the homogeneous law and in the zero-field law, again
coupled in increasing order. The mean of a spin changes by at most $|u|\chi/S$,
and $S^2=R^3\chi$. So the expected absolute difference is at most
\[
 b^\Delta\,\frac{|u|\chi}{S^2}\sum_i|f_b(i/R)|
 =\frac{b^\Delta|u|}{R^3}\sum_i|f_b(i/R)|
 \longrightarrow b^\Delta |u|\,\|f\|_1\qquad(R\to\infty),
\]
and this tends to zero with $b$, as stated in Section~\ref{sec:addfield}.

We also record that the linear positive-time smears do not all vanish in $\cH$. Take a nonzero test $f\ge0$ supported at positive times, together with its
reflection, and scale both toward the origin. The rescaled covariance
of the two smears tends to a strictly positive value. Here the moments converge because the right side of
\eqref{eq:proxy} does not change under this scaling. On the magnetic axis the same fact follows directly from the lower pair
bound \cite[(1.3)]{Mag}, for two separated bumps.

\emph{Time translations.} Let $T_t$ be the translation by $t\ge0$ in time. It is symmetric for the form $\langle F,G\rangle=\E[\overline{\Theta F}\,G]$, so
the Cauchy--Schwarz inequality gives
\[
 \|T_tF\|^2=\langle F,T_{2t}F\rangle\le\|F\|\,\|T_{2t}F\|.
\]
We iterate this and use that the ordinary $L^2$ norm of $T_tF$ does not depend on
$t$. Hence $T_t$ is a contraction. It is strongly continuous, since translated tests converge,
and it is positive, since $T_t=T_{t/2}^2$. So $T_t=e^{-tH}$ with $H\ge0$. The linear smears belong to $\cH$, since their bounded truncations converge in ordinary $L^2$.

\section{Proofs of the comparison estimates}\label{app:localtest}

We prove the inequality \eqref{eq:localtest}, the decay \eqref{eq:smoothtail}, the last step of
Theorem~\ref{thm:exterior}, and the bound \eqref{eq:cylseparate}.

\emph{A pinned block against its average.} We prove \eqref{eq:localtest} in the setting of Section~\ref{sec:conditioning}, with $B=Q_a(z)$,
$LB=Q_{La}(z)$ and $a=\lfloor\alpha R\rfloor$. First we remove the field on $LB$. Then
\cite[Lemma 2.3]{Therm} applies with $\eta/2$ and some $K$. It needs the stability \eqref{eq:stable}
at a certain tolerance up to the distance $2La$, or up to a larger fixed multiple of $La$
that includes the auxiliary windows, and we get this if we decrease $\alpha_0$. The lemma permits the exterior field. We may truncate this field and
pass to the limit, since the law is unique at fixed lattice parameters and all finite pin probabilities are positive. On the magnetic axis we can also
use \cite[Lemma 3.1]{Mag} directly.

When we restore the field on $LB$, the function $f=\E[F\mid\sigma_{LB}]$ does not
change, and its range is $D(F,LB)$. We write $Y=\sum_{i\in LB}\sigma_i$.
Throughout the interpolation, even with pins on $B$, the signed-field
bound gives
\[
 \Var Y\le C s_{La}^2,\qquad \Var \bar\sigma_B\le C .
\]
The derivative of a pinned mean of $F$ in the interior
field is the covariance of $f$ with $Y$.
The derivative of the unpinned covariance in \eqref{eq:localtest}
is the expectation of the product of the centered variables $f$, $\bar\sigma_B$ and $Y$.
By the Cauchy--Schwarz inequality, both derivatives are bounded by $C D(F,LB)s_{La}$.

The field has the strength $|u|/S$, so the interpolation changes the two sides of \eqref{eq:localtest} by at most
\[
 C(2+K)\,|u|\,\frac{s_{La}}{S}\,D(F,LB).
\]
By the scale comparisons of Section~\ref{sec:inputs},
\[
 \frac{s_{La}}{S}\asymp\left(\frac{La}{R}\right)^3\left(\frac{A_{La}}{A_R}\right)^{1/2}\le C(L\alpha)^{3-p_+/2}.
\]
The exponent is positive. If $\alpha_0$ is small enough, depending on $K$, then the remaining $\eta/2$ absorbs this error. The constant $K$
was fixed before $\alpha$, so it does not depend on $\alpha$. This proves \eqref{eq:localtest}.

The corresponding numbers in the two versions
of \cite{Huang} are as follows. The saturation estimate used in the proof of \cite[Lemma~2.3]{Therm} is Theorem~15.2 in version~1
and Theorem~14.9 in version~2, and the even-moment comparison is (44.1) of version~1, whereas (44.1) of
version~2 is a different formula. The stability condition of that lemma is \eqref{eq:stable}, see
\cite[(1.5)]{Therm}, and \cite[Proposition~3.3 and Theorem~7.1]{Hot} give its extent in units of $\xi$. See
also the version note in \cite[Section~1]{Hot}.

\emph{The decay of the smooth field.} To prove \eqref{eq:smoothtail}, we majorize the coefficients of the two averages by those of a
fixed nonnegative radial smooth bump and of its translate, both in the unit of
length $R$, up to constants that depend on $\alpha$. By positive association
the covariance can only increase, and the constants are finite because $S\asymp R^3\sqrt{A_R}$.

If $z/R$ stays bounded, we pass to a subsequence with a limiting displacement and
use Theorem~\ref{thm:bulk}. We rotate the displacement to the time axis. In the reflection
representation, we put one bump at a time $r_0$ larger than its
radius and reflect the other. The
semigroup time is then the separation minus $2r_0$, so we lose only a fixed factor. For the
bounded range of smaller displacements we use the uniform variance bound. If
$|z|/R\to\infty$, we use \eqref{eq:lattice}.

\emph{From constant pins to all assignments.} We complete the proof of Theorem~\ref{thm:exterior}. By translation we may take $x=0$. For a set $B\subset Q_{bR}(0)$
and a finite set $U$ at distance at least $dR$ from $0$, we have shown in Section~\ref{sec:propagation} that
$D(W_U^\pm,B)\le C_{b,\nu}e^{-\nu d}$.

Let $i,i'$ be assignments on $B$ and $j,j'$ assignments on $U$, and write $p(i,j)$
for the joint probability. The mean of $W_U^\pm$ given $B=i$ increases in $i$, so it lies between its values at $B-$ and $B+$, and its average
over $i$ is $\pm1$. The bound on $D$ therefore says that, for every $i$,
\[
 \frac{\Pp_R(U\pm\mid B=i)}{\Pp_R(U\pm)}=1+O_{b,\nu}(e^{-\nu d}).
\]
For $i\ge i'$ the ratio $p(i,j)/p(i',j)$ is increasing in $j$. To see this, we change
one spin at a time and use that its conditional odds increase with the other spins. The logarithm of this ratio
therefore varies in $j$ by at most its difference between $j=+$ and $j=-$, which is $O(e^{-\nu d})$ by the last display. If $i$ and $i'$
are not comparable, we compare both to the all-minus assignment. Thus
\[
 \left|\log\frac{p(i,j)\,p(i',j')}{p(i,j')\,p(i',j)}\right|\le C_{b,\nu}e^{-\nu d}
\]
for all assignments. We clear denominators and sum over $i'$ and $j'$. This compares
$p(i,j)$ with the product of its marginals. We sum over the assignments in
two events, and we extend the bound to infinite sets $U$ by a monotone class argument.
This proves Theorem~\ref{thm:exterior}.

\emph{Separating large sets.} We prove \eqref{eq:cylseparate} under the assumptions (i) and (ii) of Section~\ref{sec:patches}.
We fix the spins on some of the patches of $A$, in the order of the partition, and write $\Pp_*,\E_*$
for probabilities and expectations in this law. Let $\mathcal D$ be the event of
a given assignment on the next patch of $A$. For a constant assignment $B=\pm$ we put
\[
 W=\frac{\one_{\mathcal D}}{\Pp_*(\mathcal D)},\qquad
 F=\pm\frac{\one_{\{B=\pm\}}}{\Pp_*(B=\pm)},
\]
so that $F$ is increasing for both signs, and
\[
 \Cov_*(W,F)=\pm\left(\frac{\Pp_*(\mathcal D\mid B=\pm)}{\Pp_*(\mathcal D)}-1\right).
\]
We reveal $\Gamma$ patch by patch. Since $W$ and $F$ are independent
given the spins on $\Gamma$, this covariance is the sum over the patches of the expected
products of the increments of the two conditional means.

Every conditional mean of $W$ in this
revelation is bounded by a fixed constant. To see this, we look at the cube of radius
$4R$ about the patch. For two different boundary configurations of this cube, the conditional
probabilities of $\mathcal D$ agree up to a fixed factor, by the
ratio estimate \cite[Corollary~14.10]{Huang} on the finite cube with the same
interior pins in both laws. Boundary spins that are already pinned are
kept fixed. We average over the remaining boundary, which is possible
since the revealed layer lies outside this cube.

For the factor $F$ and a new patch $U$ of $\Gamma$, we first bound the increment by the range with the earlier
spins of the layer fixed, and then we use \eqref{eq:pins} in the law $\Pp_*$. So the mean absolute increment is at most
\[
 D_*(F,U)=\E_*[F\mid U=+]-\E_*[F\mid U=-].
\]
Only now do we use the large cube around $U$. It contains no
pinned spins and no spins of $B$. Both under $\Pp_*$ and under $\Pp_*$ given
$B=\pm$, the probability that $U$ is constantly plus, or constantly minus, is therefore a mixture of probabilities
in that cube with prescribed boundary spins. Theorem~\ref{thm:exterior}
compares each of them with the homogeneous bulk probability of the same event. They agree
up to factors between $e^{-\delta}$ and $e^{\delta}$ with $\delta=C_\nu e^{-\nu d}$, where the
constant allows for a bounded rounding error in $d$. This holds even if the common bulk probability is
arbitrarily small. By Bayes' formula,
\[
 \E_*[F\mid U=\varepsilon]=\pm\frac{\Pp_*(U=\varepsilon\mid B=\pm)}{\Pp_*(U=\varepsilon)}
 \in\pm\big[e^{-2\delta},e^{2\delta}\big]\qquad(\varepsilon=+,-),
\]
and hence $D_*(F,U)\le C_\nu e^{-\nu d}$.

The increments add up to
$|\Cov_*(W,F)|\le C_\nu q e^{-\nu d}$, so
$\Pp_*(\mathcal D\mid B=\pm)/\Pp_*(\mathcal D)$ differs from one by at most this amount.
We take logarithms and multiply the successive conditional probabilities of the $p$ patches of $A$. This
proves \eqref{eq:cylseparate} for a constant assignment $b$ of either sign.

Now we treat all assignments on $B$. For arbitrary $a$, the odds
\[
 \frac{\Pp(A=a\mid B=b)}{\Pp(A=-\mid B=b)}
\]
are increasing in $b$. Indeed, we can flip the required sites of $A$ from minus to plus one at a
time, and the odds of a single spin increase with $b$ when the other
sites of $A$ are fixed. The two extreme assignments $b=\pm$ therefore control these odds
relative to $\Pp(A=a)/\Pp(A=-)$ within twice the logarithmic error. When we sum
over $a$, we bound the common denominator, and \eqref{eq:cylseparate} follows after a change of the constant.

\section{Tail bounds for the filter}\label{app:filter}

We prove the two bounds on $Q$ in the proof of Theorem~\ref{thm:count}. Recall that $k=\lfloor\sqrt w\rfloor$,
$b=k^{-1/8}$ and $j_0=\lceil ke^{-(z+b/2)}\rceil$. We write $x=e^{-E}$. Then
\[
 Q(x)=\Pp\{\operatorname{Bin}(k,x)\ge j_0\},
\]
the probability of at least $j_0$ successes in $k$ independent trials with success probability $x$. We use the exponential Markov inequality for the centered trials. Their logarithmic
moment generating functions have second derivative at most $1/4$
under every real tilt, so a deviation of at least $ckb$ from the mean has probability at most $e^{-c'kb^2}$. Here $kb^2=k^{3/4}$.

If $E\le z$, then $x\ge e^{-z}$ and the mean $kx$ exceeds $j_0$ by at least $ckb$. Hence $1-Q(x)\le e^{-c'k^{3/4}}$, which is the first bound.

If $E\ge z+b$, then $j_0-kx\ge ckb$. We take a union bound over the choices
of $l_w$ successful trials and find
\[
 Q(x)\le \binom k{l_w} x^{l_w}\,
       \Pp\{\operatorname{Bin}(k-l_w,x)\ge j_0-l_w\}.
\]
Since $l_w$ is of order $\log w$ and $kb=k^{7/8}$ is much larger, the new threshold still exceeds the mean by at least $c''kb$.
The last factor is therefore at most $e^{-ck^{3/4}}$. It also absorbs the binomial coefficient, which is at most $k^{l_w}$, because
$l_w\log k=O((\log w)^2)$ is much smaller than $k^{3/4}$. Since $x^{l_w}=e^{-l_wE}$, this is the second bound. All constants are uniform for $z\in[y,y_1]$.

\section{Clustering, time ordering and spectral measures}\label{app:reconstruction}

\emph{Clustering.} We first show that the moments of $X$ cluster. Consider two products of compact smears. After a rotation, we can put the two groups of supports on opposite
sides of a time gap that tends to infinity. The connected expectation
is a matrix element of the time semigroup on $\Omega^\perp$, with
endpoint vectors of bounded norm, so it tends to zero. If the directions vary, then the
ordinary $L^2$ bounds are still uniform by Euclidean invariance.

We extend clustering to Schwartz tests by approximation, because the bound
of Section~\ref{sec:reconstruction} with $\|\cdot\|_1+\|\cdot\|_\infty$ is invariant under separate
translations. For joint tests we use finite tensor sums that converge in
the projective topology of the Schwartz tensor product.

\emph{Polynomials are dense.} On each finite list of smears, the polynomials are dense in
the ordinary $L^2$ space of the joint law. Indeed, a function orthogonal to the
polynomials gives a finite measure whose Fourier transform is entire
by \eqref{eq:osproxy} and has all derivatives zero at zero.
Convergence in ordinary $L^2$ implies convergence in the reflected norm.

\emph{Ordering in time.} Consider a monomial of degree $j$ in smears at positive times, in any order. We use a
smooth partition of unity in time with intervals of length $O(\delta)$,
centers spaced by $\delta$, and uniformly bounded cutoffs. On the
fixed compact support, we claim that the $L^{2j}$ norm of a smear in one such slab
is $O_j(\delta)$. For the first term of \eqref{eq:osproxy} this is clear. For the second term, $|x-y|^{-2\Delta}$
is bounded above by the corresponding kernel $|\mathbf x-\mathbf y|^{-2\Delta}$ in the two spatial
dimensions, which is locally integrable since $2\Delta<2$. The two integrations over time give a
factor $O(\delta^2)$ under the root.

The partition splits the monomial into $O_j(\delta^{-j})$ terms, and at most
$O_j(\delta^{1-j})$ of them have two time intervals that intersect. By H\"older's inequality each term has
$L^2$ norm $O_j(\delta^j)$. So by the triangle inequality
\[
 \Big\|\sum_{\text{intersecting}}\Big\|_{L^2}\le O_j(\delta^{1-j})\cdot O_j(\delta^j)=O_j(\delta).
\]
All other products have disjoint time intervals and can be ordered, as claimed in
Section~\ref{sec:reconstruction}.

\emph{The Wightman field is not Gaussian.} The same slab estimate, with the other factors bounded in every
fixed moment, allows us to remove all strips around coincident times in
moment identities. If the Wightman field were Gaussian, then the moments of $X$ would satisfy the Gaussian identities at
ordered times by continuation, and then everywhere by this approximation. This contradicts
Theorem~\ref{thm:bulk}.

\emph{Joint tests.} The bound announced in Remark~\ref{rem:joint} is
\[
 \left|\mathfrak S_j(g)\right|\le
    \sup_{x_1,\ldots,x_j}\left\{|g(x_1,\ldots,x_j)|
                 \prod_{i=1}^j q(x_i)^{-1}\right\}
       (C\sqrt{j+1})^j ,\qquad q(x)=(1+|x|^2)^{-3},
\]
for every joint test function $g(x_1,\ldots,x_j)$. By spin reversal we take $u\ge0$. Each product of lattice spins then has a
nonnegative expectation. This follows if we expand the finite free Ising weight into products of
$1+\sigma_i\sigma_k\tanh\beta$ and $1+\sigma_i\tanh h$,
sum over the signs, and take the infinite-volume limit.
On the lattice we can therefore bound $|g|$ by its weighted supremum times $\prod_iq(x_i)$, and the last factor in the
bound is then $\E_R X_R(q)^j$ instead of $(C\sqrt{j+1})^j$. The lattice estimates for variance and mean in
Section~\ref{sec:bulk} apply to the summable weight $q$ by
truncation, and they bound this moment as stated.
We first pass to the limit on finite sums of products of Schwartz
functions and then approximate $g$ in Schwartz space.
The combined polynomial weight is bounded by
$(1+\sum_i |x_i|^2)^{3j}$, and its degree is only linear in $j$.

\emph{The spectral measure in Lemma~\ref{lem:flatpackets}.} We choose a finite measure of maximal spectral
type and denote its mass marginal by $\rho$. We claim that its measure class is
$\rho(d\lambda)\,d^2p$. To see this, we average its Lorentz translates
against a probability density that is strictly positive with respect to Haar
measure on the connected Lorentz group. Every translate is equivalent
to the original measure by covariance. For any fixed starting momentum
on a shell, the orbit map is a surjective smooth submersion onto that
shell, so the average is equivalent to Lebesgue
measure in $p$. Disintegration proves the claim.

By uniqueness in the multiplicity theorem, the spectral
multiplicity is invariant almost everywhere under each Lorentz
transformation. Fubini's theorem
with the same average shows that for $\rho$-almost every $\lambda$ it is constant almost everywhere
in $p$. We absorb the density and use the usual
coordinate fibers $\C^{k(\lambda)}$ (or $\ell^2$). The representation then has the form
stated in the proof of Lemma~\ref{lem:flatpackets}.

\emph{The momentum measure in Section~\ref{sec:residue}.} The quadratic form of the centered two-point function on single smears comes from a
translation-invariant distribution of positive type, and this gives the positive tempered
momentum measure. If we multiply this measure
by the squared modulus of a test transform, we get the spectral measure
of the corresponding vector. Its support therefore lies on the
nonvacuum spectrum.

By Lorentz invariance, the conditional measures of its disintegration in the mass
are proportional to the invariant measure
on the hyperboloid, which is unique up to scale by transitivity. More precisely, we
first disintegrate with a strictly positive integrable weight
and then divide it out, so the conditional measures are locally finite.
Their invariance follows first for a countable dense subgroup, by uniqueness,
and then for the whole group, by continuity on compactly supported
tests. If we restrict to $|p|\le1$ and use temperedness, we see that $\sigma$ has at most polynomial
growth.

\section{Norm estimates and covariance for the scattering states}\label{app:haagruelle}

\emph{The domain.} In the proof of Proposition~\ref{prop:scattering} we use the domain represented by finite sequences of joint Schwartz
tests modulo the null space of the Wightman functional $\mathcal W$.
Positivity extends from sums of simple tensors by continuity. The tests form an algebra with the concatenation
product and the reversed conjugation as involution, and
the null space is a left ideal in it. Indeed,
$\mathcal W(\mathbf a^*\mathbf a)=0$ implies $\mathcal W(\mathbf a^*\mathbf c^*\mathbf c\,\mathbf a)=0$, by the Cauchy--Schwarz inequality for
$\mathbf a$ and $\mathbf c^*\mathbf c\,\mathbf a$. So the jointly smeared operators act on a
common invariant domain, and the involution gives the restriction
of the Hilbert space adjoint to it.

\emph{The spectral support of a product.} We show that the spectral support of the vector $B_{i,t}^*B_{j,t}\Omega$ in \eqref{eq:exactpair} is contained in
$\supp\widehat f_j-\supp\widehat f_i$. We translate the whole product by $z$, pair it with an
arbitrary polynomial vector, and smear in $z$ with a Schwartz
function $g$. In the two translation variables the resulting
test has the Fourier factor $\widehat g(k_1+k_2)$, multiplied by
$\widehat{\overline f_{i,t}}(k_1)\widehat f_{j,t}(k_2)$.
It vanishes if $\widehat g$ is supported off the difference set.

\emph{Packets with disjoint velocity windows.} We show that operators with disjoint velocity windows commute
up to $O(|t|^{-N})$ in any fixed finite product on the vacuum. For a packet, its adjoint and their
derivatives we use the same velocity window, that of the original
future-directed $\widehat f$.
This is justified, because complex conjugation does not change the localization in space-time.
The adjoint has the reversed momentum transfer, but its phase is
$-h_\lambda(-k)$, and this has the original gradient at the reflected point.

The Schwartz seminorms of the translation tests grow at most
polynomially in $t$, also after one differentiation in $t$. Outside
a small neighborhood of the points
\[
 x/t=(1,\mathbf k/\omega_\lambda(\mathbf k)),
       \qquad k\in\supp\widehat f ,
\]
the gradient of the phase in the Fourier inversion formula has size at least
$c(|t|+|x|)$. We use a smooth cutoff in $x/t$ and integrate by parts repeatedly. The discarded
part is therefore rapidly decreasing in every Schwartz seminorm.

The squared norm of a product on the vacuum is a finite sum of tempered Wightman distributions,
tested on the smeared products. We translate the
fixed compact test of each polynomial by its common translation
variable and integrate against a Schwartz function. This operation is continuous
into the Schwartz space of all field arguments, and we can tensor
finitely many such maps. So the bounds on the tests pass to the norm of every product that contains a discarded test.

For disjoint velocity windows the retained regions are spacelike separated
for large $|t|$, even after we add the fixed compact supports of the polynomials.
By locality the retained parts commute.

\emph{The scalar product of two limits.} To compute the scalar product of two limits, we use a smooth partition to cut the
velocity windows of all packets into pieces whose diameter is smaller than the minimum separation within either
list. In each
term of this finite multilinear expansion, each packet meets at most
one packet on the other side. We commute an adjoint past the packets with disjoint
windows, after we have moved its possible partner to the far right within the
ket list. If there is no partner, the adjoint annihilates the vacuum. If there is one, the
pair contracts by \eqref{eq:exactpair}. Ket packets without a partner give
zero by the same argument on the other side. All commutator errors
tend to zero. The sum over the partition is exactly the bosonic pairing.

\emph{Density.} Products with pairwise disjoint velocity windows are dense in the symmetric Fock space. Indeed, shell
measures are absolutely continuous in the spatial momentum by the
argument of Lemma~\ref{lem:flatpackets}, and the velocity map on
each shell is a diffeomorphism onto the open unit disk. Coincident
velocities thus form a null set in the product measure. Off this set we approximate
by tensors with pairwise disjoint velocity windows, and
then we use that the vectors $B_t\Omega$ with windows in a given open set are dense in the states with velocities there. The pairing shows that the limits do not depend on the
representatives, and it extends them to
isometries.

We exhaust the shells by increasing finite sets. The
isometries agree on overlaps, since we can choose the packet supports
in the intersection of the two mass intervals, which gives a dense set
of common representatives. A translation multiplies the
Fourier transform of a packet by a phase, so the isometries intertwine the translations.

\emph{Lorentz covariance.} We fix a proper orthochronous transformation
$\Lambda$ and transform the product $B_{1,t}\cdots B_{r,t}\Omega$. The polynomials change to other
local polynomials, and the phases become $h_\lambda(\Lambda^{-1} k)$. We interpolate linearly from these phases to $h_\lambda(k)$,
with the same parameter $s\in[0,1]$ for all packets. Both phases vanish on the shell.

To see where the packets are, let $q$ be a forward momentum on the shell and $v$ an increment. In the Minkowski
pairing,
\[
 dh_\lambda(q)[v]=v^0-\frac{\mathbf q\cdot\mathbf v}{q^0}=\frac{q\cdot v}{q^0}.
\]
We apply this at $q=\Lambda^{-1}k$ and use that $\Lambda$ preserves the pairing. Hence
\[
 d(h_\lambda\circ\Lambda^{-1})(k)[v]
 =\frac{(\Lambda^{-1}k)\cdot(\Lambda^{-1}v)}{(\Lambda^{-1}k)^0}
 =\frac{k\cdot v}{(\Lambda^{-1}k)^0}.
\]
The interpolated packet at the space-time point $x$ has the phase $t$ times the interpolation, minus $k\cdot x$. On the shell its
stationary points are therefore
\[
 \frac xt=(1-s)\frac{k}{(\Lambda^{-1}k)^0}+s\frac{k}{k^0}.
\]

For two distinct velocities we claim that these points are spacelike separated
at every $s$. We write the corresponding points as $a\mathsf u$ and $b\mathsf v$ with $a,b>0$ and unit future vectors $\mathsf u,\mathsf v$, where
$\mathsf u\cdot \mathsf v=\cosh \zeta$ with $\zeta>0$. Then
\[
 (a\mathsf u-b\mathsf v)^2=a^2+b^2-2ab\cosh\zeta<0
 \quad\Longleftrightarrow\quad e^{-\zeta}<\frac ab<e^{\zeta}.
\]
This holds at both endpoints of the
interpolation, since there the points are distinct and lie on a common spacelike
hyperplane. In the variable $x/t$, the hyperplane for $s=1$ is $\{x^0=1\}$, and for $s=0$ it is the image of this one under $\Lambda$. The two inequalities $a<e^{\zeta}b$ and $a>e^{-\zeta}b$ are linear in $(a,b)$, and
$a$ and $b$ depend linearly on $s$. So they hold for all $s$. The masses do not matter here.

By compactness the separation is uniform. We may take the transfer
supports so close to the compact shell sets that the
same separation holds off the shell. This does not change the
one-particle vectors. The integration by parts and the
locality argument above now apply uniformly to the interpolating
phases, and also after one derivative in $s$, which costs at most one
extra power of $|t|$.

More precisely, we cover $[0,1]$ by finitely many short intervals of $s$
on which the stationary sets of different packets remain in fixed,
mutually spacelike separated neighborhoods. On each interval we differentiate before we localize. The derivative of a packet annihilates the vacuum, because
the difference of the two phases vanishes on the shell. We move this derivative to the vacuum as in the limit argument of
Proposition~\ref{prop:scattering}, and the error tends to zero as $|t|\to\infty$. After integration in $s$, the limits at the two endpoints are equal.
This proves Lorentz covariance.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\urlstyle{same}

\end{document}